\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,graphicx,xcolor,microtype,needspace}
\usepackage[noadjust]{cite}
\usepackage[margin=0.91in]{geometry}
\usepackage{tikz}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usetikzlibrary{patterns,arrows.meta,shapes.geometric}
\usepackage{xurl}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\definecolor{failsK}{RGB}{204,58,52}
\definecolor{unknownK}{RGB}{224,226,230}
\definecolor{holdsK}{RGB}{34,139,74}
\definecolor{priorK}{RGB}{152,202,166}
\definecolor{archBlue}{RGB}{36,92,158}
\definecolor{archTeal}{RGB}{20,126,118}
\definecolor{archAmber}{RGB}{192,110,18}

\hypersetup{
  pdftitle={Weak Local Disorder Restores the Amoeba-Ronkin Spectral Law in Non-Hermitian Lattices},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]

\newtheorem{corollary}{Corollary}[section]
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\repart}{Re}

\renewcommand{\Re}{\repart}

\title[Weak Local Disorder Restores the Amoeba--Ronkin Spectral Law]{Weak Local Disorder Restores the Amoeba--Ronkin Spectral Law in Non-Hermitian Lattices}
\author[Dave Goel]{Dave Goel\\[6pt]\normalfont\footnotesize\NoCaseChange{First version: December 13, 2026. This version: December 13, 2026.}}

\begin{document}

\begin{abstract}
In non-Hermitian lattice systems above one dimension, open-boundary spectra can depend dramatically on sample shape even for fixed bulk hoppings. We prove that for every dimension $d \ge 2$, finite band count $b \ge 1$, finite-range matrix Laurent symbol $H(z)$, and homothetic domain $L\Omega$ with a positive Lipschitz radial profile (including all bounded convex bodies, convex polygons, disks, and octahedra), independent weak local perturbations on all directed orbital pairs within a fixed range $K \ge K_*$ restore the universal amoeba--Ronkin spectral law almost surely. Whenever $(w/L)|\log\epsilon_L| \to 0$, both vanishing-volume boundary-collar disorder (width $w = L^{1-1/(2(d+10))}$, or $L^{7/8}$ in $d=2$) and vanishing local bulk disorder force almost-sure convergence $N^{-1}\log|\det(X_L-EI)| \to \varphi(E)$ (for each fixed $E$ and jointly at planar-a.e.\ $E$) and weak convergence of the empirical spectral measure to $(2\pi b)^{-1}\Delta_E\varphi$, without assuming differentiability, uniqueness, or attainment of the Ronkin minimum. Corollaries cover fixed-width ends in $d=1$ and Gaussian noise.
\end{abstract}

\maketitle

\section{Introduction, prior work, and main result}\label{sec:intro}

A cornerstone of Hermitian condensed matter and spectral theory is Weyl and Szeg\H{o} universality: the thermodynamic-limit bulk density of states of a finite-range tight-binding operator depends only on the bulk Bloch symbol and not on the macroscopic shape of the finite sample. In non-Hermitian lattice systems (for example, when hopping amplitudes are nonreciprocal), this universality breaks down dramatically. Macroscopic boundary accumulation of eigenstates---the non-Hermitian skin effect (NHSE)---renders open-boundary spectra in dimensions $d \ge 2$ exquisitely sensitive to sample geometry \cite{ZYF22,JL23,WSW24,XXH24,XXH26}. Cutting the very same translation-invariant non-Hermitian crystal into two different polygons can yield completely different limiting eigenvalue distributions (Figure~\ref{fig:before-after}).

\begin{figure}[p]
\centering
\providecolor{failsK}{RGB}{204,58,52}
\providecolor{unknownK}{RGB}{224,226,230}
\providecolor{holdsK}{RGB}{34,139,74}
\providecolor{priorK}{RGB}{152,202,166}
\providecolor{archBlue}{RGB}{36,92,158}
\providecolor{archTeal}{RGB}{20,126,118}
\providecolor{archAmber}{RGB}{192,110,18}
\begin{tikzpicture}[font=\footnotesize, >=Latex]
\begin{axis}[
  name=axA,
  at={(0,0)},
  width=5.40cm, height=5.40cm,
  scale only axis,
  axis equal image,
  xmin=-2.15, xmax=3.55,
  ymin=-2.85, ymax=2.85,
  xtick={-2, -1, 0, 1, 2, 3},
  ytick={-2, -1, 0, 1, 2},
  xlabel={$\operatorname{Re} E$},
  ylabel={$\operatorname{Im} E$},
  xlabel style={font=\footnotesize},
  ylabel style={font=\footnotesize},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  title={\textbf{(a) Clean diamond (zero disorder)}\\[-1pt]{\scriptsize Prior theorem~\cite{Z25029453} (still true): 1D collapse}},
  title style={font=\footnotesize, align=center, yshift=2pt},
  clip=true,
]
  \addplot[black!40, densely dashed, line width=0.95pt]
    coordinates { (3.0000,0.0000) (2.9963,0.0000) (2.9854,0.0003) (2.9672,0.0011) (2.9418,0.0027) (2.9093,0.0053) (2.8698,0.0091) (2.8235,0.0144) (2.7706,0.0214) (2.7111,0.0302) (2.6454,0.0413) (2.5737,0.0546) (2.4962,0.0703) (2.4132,0.0887) (2.3251,0.1099) (2.2321,0.1340) (2.1345,0.1610) (2.0327,0.1912) (1.9271,0.2245) (1.8179,0.2610) (1.7057,0.3008) (1.5908,0.3437) (1.4736,0.3899) (1.3544,0.4393) (1.2337,0.4918) (1.1119,0.5473) (0.9894,0.6057) (0.8666,0.6670) (0.7438,0.7309) (0.6215,0.7973) (0.5000,0.8660) (0.3798,0.9369) (0.2611,1.0096) (0.1443,1.0839) (0.0299,1.1597) (-0.0820,1.2366) (-0.1910,1.3143) (-0.2968,1.3926) (-0.3991,1.4711) (-0.4977,1.5496) (-0.5924,1.6276) (-0.6829,1.7049) (-0.7691,1.7811) (-0.8508,1.8560) (-0.9278,1.9290) (-1.0000,2.0000) (-1.0674,2.0685) (-1.1298,2.1343) (-1.1872,2.1970) (-1.2396,2.2562) (-1.2870,2.3116) (-1.3294,2.3630) (-1.3668,2.4101) (-1.3993,2.4524) (-1.4271,2.4899) (-1.4501,2.5222) (-1.4686,2.5490) (-1.4826,2.5702) (-1.4924,2.5856) (-1.4981,2.5949) (-1.5000,2.5981) (-1.4982,2.5949) (-1.4930,2.5853) (-1.4846,2.5691) (-1.4732,2.5463) (-1.4592,2.5169) (-1.4428,2.4808) (-1.4242,2.4381) (-1.4038,2.3887) (-1.3818,2.3328) (-1.3584,2.2704) (-1.3341,2.2016) (-1.3090,2.1266) (-1.2835,2.0456) (-1.2577,1.9586) (-1.2321,1.8660) (-1.2067,1.7680) (-1.1819,1.6648) (-1.1580,1.5566) (-1.1350,1.4439) (-1.1133,1.3268) (-1.0931,1.2058) (-1.0745,1.0812) (-1.0576,0.9533) (-1.0427,0.8226) (-1.0299,0.6893) (-1.0193,0.5540) (-1.0109,0.4170) (-1.0049,0.2787) (-1.0012,0.1396) (-1.0000,0.0000) (-1.0012,-0.1396) (-1.0049,-0.2787) (-1.0109,-0.4170) (-1.0193,-0.5540) (-1.0299,-0.6893) (-1.0427,-0.8226) (-1.0576,-0.9533) (-1.0745,-1.0812) (-1.0931,-1.2058) (-1.1133,-1.3268) (-1.1350,-1.4439) (-1.1580,-1.5566) (-1.1819,-1.6648) (-1.2067,-1.7680) (-1.2321,-1.8660) (-1.2577,-1.9586) (-1.2835,-2.0456) (-1.3090,-2.1266) (-1.3341,-2.2016) (-1.3584,-2.2704) (-1.3818,-2.3328) (-1.4038,-2.3887) (-1.4242,-2.4381) (-1.4428,-2.4808) (-1.4592,-2.5169) (-1.4732,-2.5463) (-1.4846,-2.5691) (-1.4930,-2.5853) (-1.4982,-2.5949) (-1.5000,-2.5981) (-1.4981,-2.5949) (-1.4924,-2.5856) (-1.4826,-2.5702) (-1.4686,-2.5490) (-1.4501,-2.5222) (-1.4271,-2.4899) (-1.3993,-2.4524) (-1.3668,-2.4101) (-1.3294,-2.3630) (-1.2870,-2.3116) (-1.2396,-2.2562) (-1.1872,-2.1970) (-1.1298,-2.1343) (-1.0674,-2.0685) (-1.0000,-2.0000) (-0.9278,-1.9290) (-0.8508,-1.8560) (-0.7691,-1.7811) (-0.6829,-1.7049) (-0.5924,-1.6276) (-0.4977,-1.5496) (-0.3991,-1.4711) (-0.2968,-1.3926) (-0.1910,-1.3143) (-0.0820,-1.2366) (0.0299,-1.1597) (0.1443,-1.0839) (0.2611,-1.0096) (0.3798,-0.9369) (0.5000,-0.8660) (0.6215,-0.7973) (0.7438,-0.7309) (0.8666,-0.6670) (0.9894,-0.6057) (1.1119,-0.5473) (1.2337,-0.4918) (1.3544,-0.4393) (1.4736,-0.3899) (1.5908,-0.3437) (1.7057,-0.3008) (1.8179,-0.2610) (1.9271,-0.2245) (2.0327,-0.1912) (2.1345,-0.1610) (2.2321,-0.1340) (2.3251,-0.1099) (2.4132,-0.0887) (2.4962,-0.0703) (2.5737,-0.0546) (2.6454,-0.0413) (2.7111,-0.0302) (2.7706,-0.0214) (2.8235,-0.0144) (2.8698,-0.0091) (2.9093,-0.0053) (2.9418,-0.0027) (2.9672,-0.0011) (2.9854,-0.0003) (2.9963,-0.0000) (3.0000,0.0000) } \closedcycle;

  \addplot[failsK, line width=1.95pt] coordinates {(0,0) (3.0,0)};
  \addplot[failsK, line width=1.95pt] coordinates {(0,0) (-1.5,2.5981)};
  \addplot[failsK, line width=1.95pt] coordinates {(0,0) (-1.5,-2.5981)};

  \addplot[only marks, mark=*, mark size=1.30pt, failsK!85!black]
    coordinates { (0.0000,0.0000) (2.7428,0.0000) (-1.3714,-2.3753) (2.5503,0.0000) (-1.3714,2.3753) (-1.2751,2.2086) (-1.2751,-2.2086) (2.2279,0.0000) (2.1947,0.0000) (2.0406,0.0000) (-1.1139,1.9294) (-1.0973,1.9007) (-1.0203,1.7672) (-1.1139,-1.9294) (-1.0973,-1.9007) (-1.0203,-1.7672) (1.7827,0.0000) (1.7683,-0.0000) (-0.8913,1.5438) (-0.8841,1.5314) (-0.8913,-1.5438) (-0.8841,-1.5314) (1.4149,-0.0000) (1.3357,-0.0000) (1.2419,0.0000) (1.1400,0.0000) (1.0849,0.0000) (0.8611,-0.0000) (0.9122,-0.0000) (-0.7075,-1.2253) (-0.6679,-1.1568) (-0.6210,-1.0756) (-0.5700,-0.9873) (-0.5425,-0.9396) (-0.4306,-0.7457) (-0.4561,-0.7900) (0.5552,0.0000) (-0.2776,-0.4808) (-0.7075,1.2253) (-0.6679,1.1568) (-0.6210,1.0756) (-0.5700,0.9873) (-0.5425,0.9396) (-0.4306,0.7457) (-0.4561,0.7900) (-0.2776,0.4808) };

  \addplot[only marks, mark=star, mark size=3.6pt, line width=1.1pt, archBlue]
    coordinates {(0.5, 0.25)};

  \node[font=\tiny, text=black!65, align=right, fill=white, fill opacity=0.92, text opacity=1,
        inner sep=1.2pt, rounded corners=1pt, anchor=east] at (axis cs:3.42, 2.25)
    {Dashed deltoid outline:\\[-1pt]interior stays \textbf{empty}};
  \draw[->, line width=0.7pt, black!55] (axis cs:0.42, 2.02) -- (axis cs:-0.42, 0.85);

  \node[font=\tiny\bfseries, text=archBlue!95!black, align=right, fill=white, fill opacity=0.92, text opacity=1,
        inner sep=1.2pt, rounded corners=1pt, anchor=east] at (axis cs:3.42, 1.15)
    {Probe $E=0.5+0.25i$\\[-1pt]{\normalfont (off tripod)}};
  \draw[->, line width=0.75pt, archBlue!90!black] (axis cs:1.05, 0.96) -- (axis cs:0.57, 0.34);

  \node[font=\tiny, text=failsK!90!black, align=right, fill=white, fill opacity=0.92, text opacity=1,
        inner sep=1.3pt, rounded corners=1pt, anchor=east] at (axis cs:3.42, -1.60)
    {\textbf{1D tripod} $E^3 \in [0,27]$\\[-1pt]$+$ $L=5$ Schur dots ($N=61$)};
  \draw[->, line width=0.8pt, failsK!90!black] (axis cs:2.10, -1.16) -- (axis cs:1.80, -0.10);
\end{axis}

\draw[->, line width=1.5pt, holdsK!90!black] (5.68cm, 2.70cm) -- (7.32cm, 2.70cm);
\node[font=\scriptsize\bfseries, text=holdsK!90!black, align=center, anchor=south] at (6.50cm, 2.84cm)
  {Add weak\\[-1pt]local disorder};
\node[font=\tiny, text=black!75, align=center, anchor=north] at (6.50cm, 2.54cm)
  {collar or bulk\\[-1pt](Theorem~\ref{thm:main})};

\begin{axis}[
  name=axB,
  at={(7.60cm, 0)},
  width=5.40cm, height=5.40cm,
  scale only axis,
  axis equal image,
  xmin=-2.15, xmax=3.55,
  ymin=-2.85, ymax=2.85,
  xtick={-2, -1, 0, 1, 2, 3},
  ytick={-2, -1, 0, 1, 2},
  yticklabels={},
  xlabel={$\operatorname{Re} E$},
  xlabel style={font=\footnotesize},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  title={\textbf{(b) Same diamond $+$ weak local disorder}\\[-1pt]{\scriptsize Theorem~\ref{thm:main} (this paper): universal 2D deltoid}},
  title style={font=\footnotesize, align=center, yshift=2pt},
  clip=true,
]
  \addplot[holdsK, fill=holdsK!22, line width=1.65pt]
    coordinates { (3.0000,0.0000) (2.9963,0.0000) (2.9854,0.0003) (2.9672,0.0011) (2.9418,0.0027) (2.9093,0.0053) (2.8698,0.0091) (2.8235,0.0144) (2.7706,0.0214) (2.7111,0.0302) (2.6454,0.0413) (2.5737,0.0546) (2.4962,0.0703) (2.4132,0.0887) (2.3251,0.1099) (2.2321,0.1340) (2.1345,0.1610) (2.0327,0.1912) (1.9271,0.2245) (1.8179,0.2610) (1.7057,0.3008) (1.5908,0.3437) (1.4736,0.3899) (1.3544,0.4393) (1.2337,0.4918) (1.1119,0.5473) (0.9894,0.6057) (0.8666,0.6670) (0.7438,0.7309) (0.6215,0.7973) (0.5000,0.8660) (0.3798,0.9369) (0.2611,1.0096) (0.1443,1.0839) (0.0299,1.1597) (-0.0820,1.2366) (-0.1910,1.3143) (-0.2968,1.3926) (-0.3991,1.4711) (-0.4977,1.5496) (-0.5924,1.6276) (-0.6829,1.7049) (-0.7691,1.7811) (-0.8508,1.8560) (-0.9278,1.9290) (-1.0000,2.0000) (-1.0674,2.0685) (-1.1298,2.1343) (-1.1872,2.1970) (-1.2396,2.2562) (-1.2870,2.3116) (-1.3294,2.3630) (-1.3668,2.4101) (-1.3993,2.4524) (-1.4271,2.4899) (-1.4501,2.5222) (-1.4686,2.5490) (-1.4826,2.5702) (-1.4924,2.5856) (-1.4981,2.5949) (-1.5000,2.5981) (-1.4982,2.5949) (-1.4930,2.5853) (-1.4846,2.5691) (-1.4732,2.5463) (-1.4592,2.5169) (-1.4428,2.4808) (-1.4242,2.4381) (-1.4038,2.3887) (-1.3818,2.3328) (-1.3584,2.2704) (-1.3341,2.2016) (-1.3090,2.1266) (-1.2835,2.0456) (-1.2577,1.9586) (-1.2321,1.8660) (-1.2067,1.7680) (-1.1819,1.6648) (-1.1580,1.5566) (-1.1350,1.4439) (-1.1133,1.3268) (-1.0931,1.2058) (-1.0745,1.0812) (-1.0576,0.9533) (-1.0427,0.8226) (-1.0299,0.6893) (-1.0193,0.5540) (-1.0109,0.4170) (-1.0049,0.2787) (-1.0012,0.1396) (-1.0000,0.0000) (-1.0012,-0.1396) (-1.0049,-0.2787) (-1.0109,-0.4170) (-1.0193,-0.5540) (-1.0299,-0.6893) (-1.0427,-0.8226) (-1.0576,-0.9533) (-1.0745,-1.0812) (-1.0931,-1.2058) (-1.1133,-1.3268) (-1.1350,-1.4439) (-1.1580,-1.5566) (-1.1819,-1.6648) (-1.2067,-1.7680) (-1.2321,-1.8660) (-1.2577,-1.9586) (-1.2835,-2.0456) (-1.3090,-2.1266) (-1.3341,-2.2016) (-1.3584,-2.2704) (-1.3818,-2.3328) (-1.4038,-2.3887) (-1.4242,-2.4381) (-1.4428,-2.4808) (-1.4592,-2.5169) (-1.4732,-2.5463) (-1.4846,-2.5691) (-1.4930,-2.5853) (-1.4982,-2.5949) (-1.5000,-2.5981) (-1.4981,-2.5949) (-1.4924,-2.5856) (-1.4826,-2.5702) (-1.4686,-2.5490) (-1.4501,-2.5222) (-1.4271,-2.4899) (-1.3993,-2.4524) (-1.3668,-2.4101) (-1.3294,-2.3630) (-1.2870,-2.3116) (-1.2396,-2.2562) (-1.1872,-2.1970) (-1.1298,-2.1343) (-1.0674,-2.0685) (-1.0000,-2.0000) (-0.9278,-1.9290) (-0.8508,-1.8560) (-0.7691,-1.7811) (-0.6829,-1.7049) (-0.5924,-1.6276) (-0.4977,-1.5496) (-0.3991,-1.4711) (-0.2968,-1.3926) (-0.1910,-1.3143) (-0.0820,-1.2366) (0.0299,-1.1597) (0.1443,-1.0839) (0.2611,-1.0096) (0.3798,-0.9369) (0.5000,-0.8660) (0.6215,-0.7973) (0.7438,-0.7309) (0.8666,-0.6670) (0.9894,-0.6057) (1.1119,-0.5473) (1.2337,-0.4918) (1.3544,-0.4393) (1.4736,-0.3899) (1.5908,-0.3437) (1.7057,-0.3008) (1.8179,-0.2610) (1.9271,-0.2245) (2.0327,-0.1912) (2.1345,-0.1610) (2.2321,-0.1340) (2.3251,-0.1099) (2.4132,-0.0887) (2.4962,-0.0703) (2.5737,-0.0546) (2.6454,-0.0413) (2.7111,-0.0302) (2.7706,-0.0214) (2.8235,-0.0144) (2.8698,-0.0091) (2.9093,-0.0053) (2.9418,-0.0027) (2.9672,-0.0011) (2.9854,-0.0003) (2.9963,-0.0000) (3.0000,0.0000) } \closedcycle;

  \addplot[only marks, mark=star, mark size=3.6pt, line width=1.1pt, archBlue]
    coordinates {(0.5, 0.25)};

  \node[font=\tiny, text=holdsK!90!black, align=right, fill=white, fill opacity=0.92, text opacity=1,
        inner sep=1.2pt, rounded corners=1pt, anchor=east] at (axis cs:3.42, 2.25)
    {\textbf{Filled 2D deltoid} $F(\mathbb{T}^2)$\\[-1pt]$\operatorname{supp}(\frac{1}{2\pi}\Delta_E\varphi)$};
  \draw[->, line width=0.8pt, holdsK!90!black] (axis cs:0.45, 2.02) -- (axis cs:-0.42, 0.85);

  \node[font=\tiny\bfseries, text=archBlue!95!black, align=right, fill=white, fill opacity=0.92, text opacity=1,
        inner sep=1.2pt, rounded corners=1pt, anchor=east] at (axis cs:3.42, 1.15)
    {Probe $E=0.5+0.25i$\\[-1pt]{\normalfont (inside spectrum)}};
  \draw[->, line width=0.75pt, archBlue!90!black] (axis cs:1.05, 0.96) -- (axis cs:0.57, 0.34);

  \node[font=\tiny, text=holdsK!90!black, align=right, fill=white, fill opacity=0.92, text opacity=1,
        inner sep=1.3pt, rounded corners=1pt, anchor=east] at (axis cs:3.42, -1.85)
    {1D tripod collapse \textbf{erased};\\[-1pt]universal across \textbf{all shapes}\\[-1pt](square, diamond, disk, \dots)};
\end{axis}

\begin{axis}[
  name=axC,
  at={(0cm, -7.00cm)},
  width=13.00cm, height=4.80cm,
  scale only axis,
  xmin=4, xmax=24.3,
  ymin=0.105, ymax=0.505,
  xtick={5, 9, 14, 19, 23},
  ytick={0.12, 0.16, 0.20, 0.24, 0.28, 0.32, 0.36, 0.40, 0.44, 0.48},
  yticklabels={$0.12$, $0.16$, $0.20$, $0.24$, $0.28$, $0.32$, $0.36$, $0.40$, $0.44$, $0.48$},
  xlabel={Sample radius $L$ (matrix dimension up to $N = 2{,}209$ on square, $N = 1{,}653$ on disk, $N = 1{,}105$ on diamond)},
  ylabel={Log-potential $N^{-1}\log|\det(X_L - E I)|$},
  xlabel style={font=\footnotesize},
  ylabel style={font=\footnotesize},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  legend style={font=\tiny, at={(0.015,0.975)}, anchor=north west, fill=white, fill opacity=0.96,
                 draw=black!25, rounded corners=2pt, inner sep=2.2pt, row sep=-0.5pt,
                 cells={anchor=west}, legend columns=2, column sep=8pt},
  title={\textbf{(c) Log-potential at probe $E = 0.5 + 0.25i$}: clean shape split vs.\ local-collar restoration},
  title style={font=\small, at={(-0.095,1.03)}, anchor=south west},
  clip=true,
]
  \addplot[draw=none, fill=failsK!10, forget plot]
    coordinates { (5,0.1267) (9,0.1639) (14,0.1850) (19,0.1950) (23,0.2000) (23,0.3519) (5,0.3519) } \closedcycle;

  \addplot[holdsK, densely dashed, line width=1.45pt]
    coordinates {(4,0.3519) (24.3,0.3519)};
  \addlegendentry{Universal Ronkin limit $\varphi(E) \approx 0.35191$}

  \addplot[archBlue, densely dotted, line width=1.35pt, mark=square, mark size=1.9pt, mark options={solid}]
    coordinates { (5,0.2794) (9,0.3141) (14,0.3276) (19,0.3338) (23,0.3372) };
  \addlegendentry{Clean square (zero disorder -- holds)}

  \addplot[archTeal, line width=1.55pt, mark=diamond*, mark size=2.3pt]
    coordinates { (5,0.1893) (9,0.2626) (14,0.2866) (19,0.3006) (23,0.3124) };
  \addlegendentry{Disk $+$ local collar ($w=1+L^{3/4}$)}

  \addplot[holdsK, line width=1.85pt, mark=*, mark size=2.1pt]
    coordinates { (5,0.1582) (9,0.2064) (14,0.2409) (19,0.2603) (23,0.2730) };
  \addlegendentry{Diamond $+$ local collar ($w=1+L^{3/4}$)}

  \addplot[failsK, densely dashed, line width=1.65pt, mark=triangle*, mark size=2.4pt, mark options={solid}]
    coordinates { (5,0.1267) (9,0.1639) (14,0.1850) (19,0.1950) (23,0.2000) };
  \addlegendentry{Clean diamond (zero disorder -- collapses)}

  \node[font=\scriptsize, text=holdsK!90!black, anchor=south east, fill=white, fill opacity=0.92,
        text opacity=1, inner sep=1.2pt, rounded corners=1pt] at (axis cs:24.0, 0.357)
    {\textbf{Universal Ronkin limit} $\varphi(E) \in [0.35188, 0.35194]$};

  \draw[<->, >=Latex, line width=0.9pt, failsK!85!black] (axis cs:23.45, 0.2000) -- (axis cs:23.45, 0.3372);
  \node[font=\scriptsize, text=failsK!85!black, align=right, anchor=east, fill=white, fill opacity=0.92,
        text opacity=1, inner sep=1.5pt, rounded corners=1pt] at (axis cs:21.4, 0.144)
    {Clean diamond stalls at $0.200$\\[-1pt]($0.137$ below square, $0.152$ below $\varphi$)};
  \draw[->, >=Latex, line width=0.75pt, failsK!85!black] (axis cs:21.5, 0.160) -- (axis cs:22.85, 0.195);

  \draw[->, >=Latex, line width=1.15pt, holdsK!95!black] (axis cs:22.75, 0.206) -- (axis cs:22.75, 0.268);
  \node[font=\scriptsize, text=holdsK!90!black, align=right, anchor=east, fill=white, fill opacity=0.92,
        text opacity=1, inner sep=1.5pt, rounded corners=1pt] at (axis cs:22.35, 0.223)
    {Adding local collar lifts\\[-1pt]diamond $+0.073$ toward $\varphi(E)$};
\end{axis}
\end{tikzpicture}
\caption{\textbf{Clean shape-dependent collapse versus disorder-restored universality on the three-hop lattice $F(z_1,z_2) = z_1 + z_2 + (z_1 z_2)^{-1}$.}
(a)~\textbf{Clean diamond (zero disorder; prior theorem~\cite{Z25029453}, which remains true):} eigenvalues collapse onto the one-dimensional red tripod $E^3 \in [0, 27]$ (solid rays and certified $L=5$ Schur dots, with a $16$-fold zero), leaving the interior of the dashed deltoid outline empty and driving the log-potential strictly below the Ronkin minimum $\varphi(E)$ at interior points such as the blue probe $E = 0.5 + 0.25i$.
(b)~\textbf{Same diamond with weak local disorder (Theorem~\ref{thm:main}, this paper):} adding arbitrarily weak local random perturbations on a vanishing boundary collar (or throughout the bulk) erases the one-dimensional collapse and restores the universal amoeba--Ronkin eigenvalue measure $\frac{1}{2\pi}\Delta_E\varphi$ supported on the entire filled green three-cusped Steiner deltoid $F(\mathbb{T}^2)$ across all convex and positive Lipschitz-radial domains.
(c)~Exploratory finite-section log-potentials (double-precision LU; range-$1$, width-$1+L^{3/4}$ sweep of Section~\ref{subsec:gpu}) at the probe $E = 0.5 + 0.25i$ (three-seed means, amplitude $\epsilon_L = L^{-1}$). Unperturbed clean square and diamond cuts split sharply (shaded deficit), whereas adding local boundary-collar mixing lifts the diamond steadily toward the certified interval-arithmetic Ronkin limit $\varphi(E) \approx 0.35191$, closing over half the clean deficit toward the square and disk cuts.}
\label{fig:before-after}
\end{figure}

To capture the thermodynamic-limit open-boundary spectrum in arbitrary dimension, Wang, Song, and Wang \cite{WSW24} introduced the amoeba formulation of non-Bloch band theory, building on the algebraic amoeba and Ronkin function of Passare and Rullg\aa rd \cite{PR04}. They conjectured that the limiting normalized log-determinant is the minimum $\varphi(E) = \inf_{u \in \mathbb{R}^d} R_E(u)$ of the Ronkin function of $\det(H(z) - E I_b)$, with limiting bulk eigenvalue measure $(2\pi b)^{-1}\Delta_E\varphi$, and proposed that weak local randomness near the boundary eliminates shape-dependent exceptions (\cite[\S IV, Fig.~4, and note~34]{WSW24}). Subsequent analyses by Xiong, Xing, and Hu \cite{XXH24,XXH26} mapped geometry-dependent clean spectra and posed perturbation-induced convergence to the amoeba limit as an open problem arising from non-commutativity of the thermodynamic and zero-perturbation limits.

Rigorous mathematical progress has clarified both the one-dimensional theory and the deterministic obstruction in two dimensions (summarized in Table~\ref{tab:lit}):
\begin{itemize}
\item \emph{General upper bound and clean 2D cut dependence.} Using the F\o lner determinant approximation of Li and Thom \cite{LT14}, Iggulden-Schnell, Clawd, and Wren \cite{Z25029453} recorded the general deterministic upper bound $\limsup N^{-1}\log|\det(T_L - EI)| \le \varphi(E)$ along F\o lner sequences and proved a sharp geometric dichotomy for the clean three-hop scalar symbol $f(z_1, z_2) = z_1 + z_2 + t(z_1 z_2)^{-1}$ (plotted at $t=1$ as $F(z)$ in Figure~\ref{fig:before-after}): the clean amoeba formula holds on square cuts (via a $2$-regularized Fredholm determinant and interval certificate) yet fails on diamond cuts, where eigenvalues collapse onto a one-dimensional tripod with logarithmic potential strictly below $\varphi(E)$ across a positive-area deltoid. The unperturbed clean Euclidean disk for this three-hop symbol remains open (Open Quantum Problems M17 \cite{OQPM17}).
\item \emph{One-dimensional multiband and random Toeplitz theory.} In $d = 1$, classical scalar and block open-boundary spectra follow from Schmidt--Spitzer \cite{SS60}, Widom \cite{Wid74}, and B\"ottcher--Grudsky \cite{BG05}; Kaneshiro and Peters \cite{KP25,KP26} grounded the clean multiband amoeba formulation via Wiener--Hopf factorization, while Koekenbier and Schulz-Baldes \cite{KSB26} and Giandinoto and Shapiro \cite{GS26} analyzed local and structured perturbations of 1D block and tridiagonal Toeplitz operators. For randomly perturbed Toeplitz and Fredholm operators, Basak, Paquette, and Zeitouni \cite{BPZ19,BPZ20,B25}, Sj\"ostrand, Vogel, Becker, and Oltman \cite{SV21a,SV21b,BOV26}, and No\"el \cite{Noel26} (for $d$-dimensional hypercube twisted Toeplitz operators) established probabilistic spectral regularization under global dense unstructured random perturbations. As shown in Section~\ref{sec:eig}, local finite-range noise behaves qualitatively differently from dense unstructured matrix noise: dense noise breaks diagonal-tilt invariance and yields the periodic-boundary pushforward (for instance the unit circle on the unilateral shift $H(z) = z_1$), whereas vanishing local finite-range noise preserves the amoeba potential $\varphi(E) = \log|E|$ and keeps the spectrum at $0$.
\end{itemize}

\begin{table}[ht]
\centering
\caption{Chronological comparison of prior spectral-limit results for non-Hermitian lattice and Toeplitz operators versus Theorem~\ref{thm:main} and Corollaries~\ref{cor:fixedE}--\ref{cor:gauss}.}\label{tab:lit}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.90cm}>{\raggedright\arraybackslash}p{2.00cm}>{\raggedright\arraybackslash}p{4.10cm}>{\raggedright\arraybackslash}p{3.95cm}@{}}
\toprule
Work & Dim.\ / bands & Geometry / perturbation & Limiting spectral law \\
\midrule
Schmidt--Spitzer~\cite{SS60}; Widom~\cite{Wid74}; B\"ottcher--Grudsky~\cite{BG05} & $d=1$, $b \ge 1$ & Clean 1D open interval (scalar / block) & Classical 1D Toeplitz / Widom limit \\
\addlinespace[3pt]
Basak--Paquette--Zeitouni~\cite{BPZ19,BPZ20,B25}; Sj\"ostrand--Vogel~\cite{SV21a,SV21b}; Becker--Oltman--Vogel~\cite{BOV26}; No\"el~\cite{Noel26} & $d \ge 1$, $b=1$ & Dense unstructured random matrix noise & Periodic-boundary (PBC) Weyl pushforward \\
\addlinespace[3pt]
Zhang--Yang--Fang~\cite{ZYF22}; Jiang--Lee~\cite{JL23}; Xiong--Xing--Hu~\cite{XXH24,XXH26} & $d \ge 2$, $b \ge 1$ & Clean cuts (polygons, disks) & Shape-dependent NHSE; perturbation limit open \\
\addlinespace[3pt]
Wang--Song--Wang~\cite{WSW24} & $d \ge 1$, $b \ge 1$ & Amoeba conjecture; boundary randomness & Conjectured $(2\pi b)^{-1}\Delta_E\varphi$ \\
\addlinespace[3pt]
Kaneshiro--Peters~\cite{KP25,KP26}; Koekenbier--Schulz-Baldes~\cite{KSB26}; Giandinoto--Shapiro~\cite{GS26} & $d=1$, $b \ge 1$ & Clean or local/finite-rank 1D perturbations & 1D multiband / local Toeplitz limits \\
\addlinespace[3pt]
Li--Thom~\cite{LT14}; Iggulden-Schnell--Clawd--Wren~\cite{Z25029453} & All $d, b \ge 1$ (upper); $d=2$, $b=1$ (cuts) & F\o lner upper bound; clean 2D square vs.\ diamond & Upper bound $\le \varphi$; square holds, diamond fails \\
\addlinespace[3pt]
\textbf{This paper} (Thm.~\ref{thm:main}, Cors.~\ref{cor:fixedE}--\ref{cor:gauss}) & \textbf{All $d \ge 2$ (Cor.~\ref{cor:1d}: $d=1$), $b \ge 1$} & \textbf{Lipschitz-radial / convex domains; vanishing local collar or bulk disorder ($O(1)$ ends in $d=1$)} & \textbf{Almost-sure $(2\pi b)^{-1}\Delta_E\varphi$ (potential at every fixed $E$)} \\
\bottomrule
\end{tabular}
\end{table}

The general higher-dimensional lower bound---proving that independent weak random perturbations on all directed orbital pairs within a sufficiently large fixed range, supported on a vanishing boundary collar or throughout the bulk, universally restore the amoeba--Ronkin limiting bulk empirical eigenvalue measure across domains with a positive Lipschitz radial function (including all bounded convex bodies with interior), arbitrary dimensions, and multiband symbols---has remained open. We resolve this question across all $d \ge 2$ (Theorem~\ref{thm:main}), extend it to every fixed complex energy without exception (Corollary~\ref{cor:fixedE}), establish a constant-width end-disorder theorem for arbitrary multiband 1D chains (Corollary~\ref{cor:1d}), and cover unbounded real and complex Gaussian disorder (Corollary~\ref{cor:gauss}). We state explicitly what remains open: deterministic unperturbed curved domains such as the clean disk of Open Quantum Problems M17 (Open Question~11.1) and fixed-width $O(1)$ boundary layers in dimensions $d \ge 2$ (Open Question~11.2), as well as eigenvector skin localization and individual outlier control (which are distinct from bulk empirical measure convergence).

\subsection{Result and conventions}\label{subsec:setup}

Let $d \ge 2$, $p = d - 1$, and $b \ge 1$ be fixed. A symbol is any finite Laurent sum
\[
  H(z) = \sum_{k \in \mathbb{Z}^d} H_k z^k, \qquad H_k \in \mathbb{C}^{b\times b}.
\]
Put $r_0 = 1 + \max(\{0\} \cup \{\|k\|_\infty : H_k \ne 0\})$. Use the maximum norm on physical coordinates unless indicated otherwise. For a fixed energy $E \in \mathbb{C}$, write
\[
  P_E(z) = \det(H(z) - E I_b), \qquad
  R_E(u) = \int_{\mathbb{T}^d} \log|P_E(e^{u + i\theta})|\,dm(\theta), \qquad
  \varphi(E) = \inf_{u \in \mathbb{R}^d} R_E(u).
\]
Here $m$ is Haar probability measure on $\mathbb{T}^d$. We normalize the potential per lattice cell; the final empirical eigenvalue probability measure carries an additional factor $1/b$.

\smallskip
\noindent\emph{Geometry.} Fix a center $c \in \mathbb{R}^d$ and write $\Sigma = \partial[-1, 1]^d$. Take any positive Lipschitz function $\rho$ on $\Sigma$, with $0 < m \le \rho \le M$ and Lipschitz constant $D$. Define the positively homogeneous bijection $F: \mathbb{R}^d \to \mathbb{R}^d$ by $F(t\sigma) = t\rho(\sigma)\sigma$ ($t \ge 0$, $\sigma \in \Sigma$) and let
\[
  \Omega = c + \{t\rho(\sigma)\sigma : 0 \le t < 1,\ \sigma \in \Sigma\}
\]
(one may equivalently use the closed domain $0 \le t \le 1$ throughout). This class includes all bounded convex bodies with interior, taking any interior center: if the centered body contains a cube of radius $m$ and lies in one of radius $M$, its Minkowski functional is subadditive, bounded by $\|x\|_\infty / m$, and hence $1/m$-Lipschitz, and its reciprocal on $\Sigma$ is the radial function $\rho$. Our setting assumes $\rho$ itself is Lipschitz (a Lipschitz boundary with a tangential ray need not satisfy this condition).

For integer $L \to \infty$, use the lattice cells $\Lambda = L\Omega \cap \mathbb{Z}^d$, $N = |\Lambda|$, and orbital indices $(x, \alpha)$ with $x \in \Lambda$ and $1 \le \alpha \le b$. Put $T_{x, y} = H_{x - y}$. Set
\[
  a = \frac{1}{d + 10}, \qquad w = L^{1 - a/2}, \qquad
  A = \big\{x \in \Lambda : F^{-1}(x - L c) \in (-(L - w), L - w)^d\big\}.
\]
In the plane ($d = 2$) we may instead take $w = L^{7/8}$. Write $S = \Lambda \setminus A$ and let $B$ consist of $S$ together with all cells of $A$ at maximum-norm distance at most $2 r_0$ from $\mathbb{Z}^d \setminus A$. The collar is $B$, including this fixed buffer. In particular $N \asymp L^d$ and $|B| = O(w L^p)$.

\smallskip
\noindent\emph{Disorder.} An entry always means a directed pair of orbital indices, loops included. The independent complex-valued random variables $\xi_e$ may have different laws. We assume constants $B_0 \ge 1$, $C_0 \ge 1$, and $\alpha > 0$, independent of indices and system size, such that
\begin{equation}\label{eq:disorder}
  |\xi_e| \le B_0, \qquad \sup_{z \in \mathbb{C}} \Pr(|\xi_e - z| \le t) \le C_0 t^\alpha \qquad (0 < t \le 1).
\end{equation}
Examples include independent uniform phases or real or complex variables with uniformly bounded densities on a fixed compact set. No symmetry or zero-mean assumption is required, and independence is needed only within each matrix $X_L$.

\begin{theorem}[Universal amoeba--Ronkin spectral law under vanishing local disorder]\label{thm:main}
There is a fixed $K_* = K_*(d, b, r_0, m, M, D) < \infty$ such that for any fixed integer $K \ge K_*$ the following holds. On every directed pair of orbital indices whose cells have maximum-norm distance at most $K$ and both belong to $B$, add $\epsilon_L \xi_e$. Take either
\begin{enumerate}
\item this boundary-collar perturbation alone, with $0 < \epsilon_L \le C$, or
\item the same perturbation on all pairs of cells in $\Lambda$ at distance at most $K$, with $\epsilon_L \to 0$.
\end{enumerate}
In both cases require
\begin{equation}\label{eq:amp}
  \frac{w}{L}|\log\epsilon_L| \longrightarrow 0.
\end{equation}
This allows arbitrary fixed inverse powers of $L$ (and a fixed positive amplitude in case~(1)). If $X_L$ denotes the resulting matrix, then almost surely
\begin{equation}\label{eq:main_law}
  \frac{1}{N}\log|\det(X_L - E I)| \longrightarrow \varphi(E) \quad \text{for planar Lebesgue-a.e.\ } E, \qquad
  \frac{1}{b N}\sum_{j = 1}^{b N} \delta_{\lambda_j(X_L)} \Longrightarrow \frac{1}{2\pi b}\Delta_E \varphi.
\end{equation}
\end{theorem}

Eigenvalues are counted with algebraic multiplicity and the Laplacian is distributional. We first prove the almost-sure potential assertion at every fixed $E$ with $[z^0]P_E \ne 0$ (a polynomial in $E$ with leading term $(-E)^b$), and extend it to every fixed $E \in \mathbb{C}$ in Corollary~\ref{cor:fixedE}. The proof requires neither a finite or unique minimizing tilt, nor transverse torus zeros, simple bands, or differentiability of $R_E$ (see Figure~\ref{fig:proof-arch} for the five-stage architecture). While the deterministic upper inequality along F\o lner sequences follows from Li and Thom \cite{LT14} as recorded in \cite{Z25029453}, the new heart of the theorem is the matching almost-sure lower bound after local mixing, establishing a sublinear-collar, fixed-range version of the boundary-randomness proposal of \cite[\S IV and note~34]{WSW24} for a specified ensemble.

\section{Uniform bounds with tilted coefficients}\label{sec:tilted}

Fix a nonexceptional energy $E$ (with $[z^0]P_E \ne 0$) until Section~\ref{sec:eig} (see Corollary~\ref{cor:fixedE} for all fixed energies) and suppress its subscript. Let $T_E = T - E I$. A tilt $u \in \mathbb{R}^d$ multiplies the $(x, y)$ block of $T_E$ by $e^{u\cdot(x - y)}$. All implicit constants below may depend on $H, E, b, d$ and the fixed geometry and ranges, never on $L$, the chosen tilt in the stated ball, the locations of the cutting planes, or the minor.

\begin{lemma}[Uniform logarithmic tails]\label{lem:tails}
The function $R$ is finite, bounded below, convex, and globally Lipschitz. For constants $C, \beta > 0$,
\begin{equation}\label{eq:tails}
  m\{|P_E(e^{u + i\theta})| < s\} \le C s^\beta \qquad \text{for all } u \in \mathbb{R}^d,\ 0 < s \le 1.
\end{equation}
\end{lemma}

\begin{proof}
Take an integer direction $v$ separating the dot products with the finitely many exponents of $P_E$, for example successive powers of an integer greater than twice the largest coordinate difference plus two. Restrict to $\theta + t v$ and clear a monomial. This yields a one-variable polynomial of fixed degree $q$ with a coefficient of modulus $|[z^0]P_E|$. If $q = 0$ the assertions are immediate. Otherwise its leading coefficient in modulus times $\prod_j \max(1, |\zeta_j|)$, for roots $\zeta_j$, is at least $2^{-q}|[z^0]P_E|$ by expansion. Its modulus on the unit circle equals this product times the product of the normalized root distances. A sublevel event forces one such distance below $2(s/|[z^0]P_E|)^{1/q}$. The measure of an arc with normalized distance below $t$ is at most $4t$ (for roots outside the circle invert and conjugate the root; for roots inside use the chord bound between a closest point and any point of the arc). Averaging over the base point proves \eqref{eq:tails} with $\beta = 1/q$, and integration gives the lower bound and local integrability.

For any real direction $v'$, average the subharmonic functions $\log|P_E(e^{u + z v' + i\theta})|$ over $\theta$. The result depends only on $\Re z$ by translation invariance, and is subharmonic by the mean inequality, local upper bounds, and upper semicontinuity via reverse Fatou. It is therefore convex in $\Re z$, equivalently its distributional second derivative is nonnegative. The bound $R(u) \le C + \max_{k \in \supp P_E} k\cdot u$, applied along both directions of a line and using monotonicity of secant slopes, yields Lipschitz constant $\max_k |k|_2$.
\end{proof}

Use $U \ge 1$ as the allowed tilt size and write
\[
  F_L = C L^p (U + \log(2L))\log(2L).
\]
The constant may increase from one display to the next.

\begin{lemma}[Local volume estimate]\label{lem:vol}
In the core $A$ omit at most $C_1 L^p$ row and the same number of column indices. Let $D_u$ denote the determinant of the resulting square submatrix at tilt $u$, $|u|_2 \le U$. Let $g$ be continuous piecewise affine, cut by at most $C_2$ planes, with Lipschitz constant at most $1$. Denote by $D_{u, g}$ the determinant after multiplying entries by $e^{g(x) - g(y)}$. Then
\begin{equation}\label{eq:local_vol}
  \log|D_{u, g}| \le \sum_{x \in A} R(u + \nabla g(x)) + F_L.
\end{equation}
Either incident slope may be used on an interface. The same estimate with $g = 0$ holds for the exterior of $A$ in a twisted periodic box of side $O(L)$ containing $A$ away from its seams, where the tilt applies to the original hopping vectors across a seam and the seam adds unit phases.
\end{lemma}

\begin{proof}
The positively homogeneous map $F$ is bi-Lipschitz: for $x = t\sigma$, $y = s\tau$ with $t \ge s$, we have $s\|\sigma - \tau\|_\infty \le 2\|x - y\|_\infty$, so $F$ has Lipschitz constant at most $3M + 2D$ and $F^{-1}$ has Lipschitz constant at most $3/m + 2D/m^2$. Fix $C_F \ge 1$ exceeding both bounds. A tube of thickness $h \in [1, O(L)]$ around a scaled boundary has $O(L^p h)$ lattice points, obtained by covering its parametrization with $O((1 + L/h)^p)$ patches of diameter $O(h)$. The same estimate holds for each cutting plane inside the enclosing box and its seams, and also establishes the volume bounds of Section~\ref{subsec:setup}.

Partition lattice rows into maximal dyadic cubes of side $m'$ inside one piece and one region: take a dyadic box of side comparable to $L$, subdivide until the closed geometric cube lies inside a single piece, and at unit scale assign any remaining lattice sites separately, using half-open cubes for unique membership. Except for the initial box, each cube's parent met the boundary or an interface. The tube estimate gives $O((L/m')^p)$ cubes at scale $m'$, whence $\sum (m')^p = O(L^p \log(2L))$.

For the matrix $V$ of retained rows and columns, $|\det V|^2 = \det(V V^*)$ is bounded by the product of determinants of the diagonal Gram blocks on cubes (by successive Schur complementation and positive regularization, or orthogonal projection of each new group of rows off its predecessors). The log of each block volume is the sum of the logs of its row singular values, counting zeros. Clip each log below at $-Q$, with $Q = C_3(U + \log(2L))$. Pad missing cube rows and absent columns by zeros; the new zero rows require adding back at most $Q$ per omitted row.

Compare this padded block with the full periodic cube at the constant tilt $u + \nabla g$ of the piece, padded in the same column space. The difference is supported in rows within hopping range of a cube face, omitted rows, and rows meeting omitted columns. The first count is $O((m')^p)$ (even when the cube is smaller than the hopping range), and the latter two sum to $O(L^p)$ by bounded degree. Twists are free because they modify only face rows. Both operator norms are bounded by $\exp(C_4(1 + U))$ via absolute row and column sums. A rank-$k$ change shifts each singular-value counting function by at most $k$ (by the min-max principle restricted to the kernel of the change), so integration against the clipped logarithm costs at most $k(Q + C_4(1 + U))$.

The torus Fourier transform gives $b\times b$ matrices on the shifted regular grid. Averaging each auxiliary twist uniformly makes the clipped log sum equal to the continuum clipped integral times the cube volume; choose a twist attaining at most this mean. The smallest singular value of a symbol matrix is at least $|P_E|/\exp((b - 1) C_4(1 + U))$. By \eqref{eq:tails} the clipping error per cell is bounded by
\[
  \frac{b C}{\beta}\exp\big\{\beta\big[(b - 1) C_4(1 + U) - Q\big]\big\},
\]
which is $O(L^{-10d})$ for $C_3 > 2(b - 1)C_4 + (10d + 1)/\beta + 1$. Summing the rank costs proves \eqref{eq:local_vol}.
\end{proof}

\section{Cutting a twisted torus}\label{sec:torus}

Write $n = |A|$. A hole is an omitted orbital index; allow holes only at cells within distance $r_0$ of $\mathbb{Z}^d \setminus A$. For a minor write $q_{x,\alpha}$ for the column-hole indicator minus the row-hole indicator and put $q_x = \sum_\alpha q_{x,\alpha}$, so $\sum q_x = 0$. Put $M_q = \sum (x - L c) q_x$, so $|M_q| = O(L^d)$.

\begin{lemma}[Existence of a large tilted core minor]\label{lem:minor}
At every tilt in Lemma~\ref{lem:vol} there exists an allowed minor with
\begin{equation}\label{eq:minor_lb}
  \log|D_u| \ge n R(u) - F_L.
\end{equation}
For any such minor,
\begin{equation}\label{eq:minor_slope}
  \sum g(x) q_x \le \sum_{x \in A} \big(R(u + \nabla g(x)) - R(u)\big) + 2 F_L, \qquad
  \log|D_u| = \log|D_0| + u\cdot M_q.
\end{equation}
\end{lemma}

\begin{proof}
Enclose $A$ well away from the seams of a periodic lattice cube of integer side $m' \asymp L$. Under a real frequency twist the average log-determinant is $(m')^d R(u)$ by the shifted-grid argument without clipping and \eqref{eq:tails}; choose a twist attaining at least this value. Use the gauge with all phases on the wrap-around edges so the interior block is the exact tilted matrix. In the determinant permutation expansion, fix all directed cross-cut edges. On either side the remaining row and column counts agree because a permutation crosses equally often in each direction. The grouped summand equals, up to sign, the cross-edge product times one interior and one exterior minor. At most $C L^p$ orbitals can cross the cut in either direction, each of bounded degree, yielding $\exp(O(L^p))$ patterns whose cross products have log modulus at most $O(L^p(1 + U))$. The exterior contribution is at most $((m')^d - n)R(u) + F_L$ by Lemma~\ref{lem:vol}. The triangle inequality gives \eqref{eq:minor_lb}, absorbing constants. Multiplying retained rows and columns by opposite exponential factors leaves precisely the indicated sums over holes; applying \eqref{eq:local_vol} yields \eqref{eq:minor_slope}.
\end{proof}

We always select a maximizing minor with ties broken by a fixed order on the finite list, making its dependence on $u$ measurable without any continuous selection of torus twists.

\section{Cancelling the mean boundary current}\label{sec:current}

Let $\kappa$ be a nonnegative smooth unit-mass kernel supported in the Euclidean unit ball and take $r = L^{-a}$. Average $R(v + \xi)$ with density $r^{-d}\kappa(\xi/r)$ to form $S_r(v)$. The Lipschitz bound gives $\|\nabla^2 S_r\| \le C/r$ by differentiating the kernel once against the bounded weak first derivative. Set
\[
  V = L^{2a}, \qquad U = 2V + 2, \qquad h = L^{-4a}.
\]
Minimize $S_r$ on $|v|_2 \le V$, writing $v$ for a minimizer. Then
\begin{equation}\label{eq:Sr_min}
  v\cdot\nabla S_r(v) \le 0, \qquad |\nabla S_r(v)|_2 \le \frac{S_r(0) - \inf R}{V}.
\end{equation}
For an interior minimum the gradient vanishes; at the boundary it points inward normally and the convex tangent inequality at zero gives \eqref{eq:Sr_min}. Throughout Sections~\ref{sec:current}--\ref{sec:dpp}, expectations refer to auxiliary choices of minors, independent of the eventual entry noises.

Choose the maximizing minor at $u = v + \xi$. Taking $g(x) = h e\cdot(x - L c)$ in \eqref{eq:minor_slope}, where $e = v/|v|_2$ if $v \ne 0$, averaging, and using Taylor's theorem gives
\[
  e\cdot\mathbb{E} M_q \le n e\cdot\nabla S_r(v) + O(n h/r + F_L/h).
\]
Since $|\xi\cdot M_q| \le C r L^d$, $S_r(v) \ge \varphi$, and $v\cdot\nabla S_r(v) \le 0$, equations \eqref{eq:minor_lb}--\eqref{eq:Sr_min} imply
\begin{equation}\label{eq:ED0}
  \mathbb{E}\log|D_0| \ge n\varphi - O\big(r L^d + F_L + V(n h/r + F_L/h)\big) = n\varphi - o(N).
\end{equation}
When $v = 0$ the term involving $V$ is unnecessary. In the last estimate $V h / r = L^{-a}$ and $V F_L/(h L^d) = O(L^{-1 + 8a}\log^2 L)$. This step removes a possibly diverging tilt before we use the minor.

Partition the faces of $\Sigma$ into congruent axis-parallel boxes, with a common integer number of divisions per dimension comparable to $L^a$. Distance along each angular coordinate is scaled by $L$ when counting cells, so the physical box side is $\ell \asymp L^{1 - a}$. Assign boundary ties once and for all, using the first face then the first subinterval in a fixed enumeration. For any such box $W$, let $q(W)$ sum the charges of cells whose direction $(x - L c)/\|x - L c\|_\infty$ is assigned there; only cells in the hole strip enter.

\begin{lemma}[Small mean patch charge]\label{lem:patch_mean}
Uniformly in $W$,
\begin{equation}\label{eq:patch_mean}
  |\mathbb{E} q(W)| = O(\ell^p L^{-a}).
\end{equation}
\end{lemma}

\begin{proof}
The cone of $W$ is defined by at most $2p + 1$ linear inequalities $\nu_j\cdot(x - L c) \ge 0$ with Euclidean unit normals (for instance on the positive first face, $X_1 \ge 0$ and $\alpha_i X_1 \le X_i \le \beta_i X_1$ for $X = x - L c$). Set $t = L^{1 - 2a}$ and apply \eqref{eq:minor_slope} with both signs of
\[
  g(x) = h\max\big\{0, \min\big(t, \min_j \nu_j\cdot(x - L c)\big)\big\}.
\]
There are $O(L \ell^{p - 1} t)$ cells with nonzero slope (choosing slopes on interfaces arbitrarily among adjacent values): in each unit slice at axial coordinate $s$ in the cone, the transverse box has side $O(1 + s\ell/L)$, so for $s \ge t$ its transition strips have width $O(1 + t)$ at the transverse boundary while smaller $s$ cost at most the entire slice, still $O(\ell^{p - 1} t)$ points; summing over $s$ proves the count. At the hole strip the radial coordinate is comparable to $L$ and within a constant of $L - w$ in the $F^{-1}$ parametrization, so all intermediate or tied cells lie over an $O(t/L)$ angular neighborhood of the box edges. Covering that portion of the scaled cube face by $O(\ell^{p - 1} t)$ unit patches and using the Lipschitz bound for $F$ (including points just across a tied face) shows that replacing $g/(ht)$ by the box indicator on the hole strip costs $O(\ell^{p - 1} t)$.

Averaging \eqref{eq:minor_slope} first turns the translated $R$ values into $S_r$. On the slope region the difference costs at most $C h(V^{-1} + h/r)$ per cell by \eqref{eq:Sr_min}. Dividing by $h t$ yields the total bound
\[
  C\big[\ell^{p - 1} t + L\ell^{p - 1}(V^{-1} + h/r) + F_L/(h t)\big].
\]
The final term is $O(L^{d - 2 + 8a}\log^2 L)$, whereas $\ell^p L^{-a} \asymp L^{d - 1 - d a}$; the exponent difference is $1 - (d + 8)a = 2a$, and the first two terms have the claimed order.
\end{proof}

\section{One large minor with all patch imbalances small}\label{sec:dpp}

\begin{lemma}[Simultaneous minor concentration via projection DPP]\label{lem:dpp}
There exists one allowed minor satisfying simultaneously
\begin{equation}\label{eq:dpp}
  \log|D_0| \ge n\varphi - o(N), \qquad |q(W)| \le C \ell^p L^{-a} \quad \text{for every } W.
\end{equation}
\end{lemma}

\begin{proof}
Put $m_A = b n$ and concatenate $[I_{m_A} \mid (T_E)_A]$. Selecting one identity column for each deleted row and precisely the retained columns on the right produces a maximal minor of determinant $\pm D_0$. Outside the allowed strip the left columns are forbidden and the right columns compulsory. On each strip patch the total selected count among the two copies of its orbital indices equals the orbital count minus $q(W)$.

Work on the finite family of admissible nonzero minors. The law in \eqref{eq:ED0} has mean column indicator vector $m$. With this same $m$, maximize over all probability laws $\pi$ on the family:
\[
  2\,\mathbb{E}_\pi \log|D_0| - \sum_I \pi_I \log\pi_I.
\]
The family's logarithmic cardinality is $O(L^p)$, so the optimizer loses at most $O(L^p)$ in \eqref{eq:ED0}. We detail its concentration property, since cancellation only in the original mixture would be insufficient.

First mix the original law with a fraction $\delta > 0$ of a full-support law and prescribe those mixed marginals. The maximum is attained by compactness and has strictly positive weights, as mixing toward the positive feasible law increases entropy with infinite right derivative at any zero weight. Stationarity on the affine constraint space implies $\pi_I \propto |D_0(I)|^2 \prod_{i \in I} w_i$ for positive $w_i$ (the derivative annihilates the nullspace of the mass and marginal equations and hence lies in their row span). Delete forbidden columns. The compulsory columns are linearly independent since some admissible minor is nonzero; project all other columns onto their orthogonal complement and choose an orthonormal basis there. Expansion along the compulsory columns rescales all absolute determinants by the same positive factor. Multiply each remaining column by $\sqrt{w_i}$ and orthonormalize the rows by an invertible left multiplier, obtaining a matrix $Q$ with $Q Q^* = I$. Probabilities on the full set of remaining columns are then its squared maximal minors, summing to one by Cauchy--Binet---a projection determinantal point process with kernel $Q^* Q$ \cite{BBL09}.

For a subset $J$ of remaining columns and selected count $X$ therein, Cauchy--Binet with weights $z$ on $J$ gives
\[
  \mathbb{E} z^X = \det\big(I + (z - 1) Q_J Q_J^*\big).
\]
All eigenvalues of $Q_J Q_J^*$ lie in $[0, 1]$ and at most $|J|$ are nonzero, so $X$ has the law of a sum of at most $|J|$ independent Bernoulli variables. Bounding the second derivative of each log moment generating function by $1/4$ and optimizing the exponential Markov bound gives $\Pr(|X - \mathbb{E} X| \ge t) \le 2\exp(-2 t^2 / |J|)$ for nonempty $J$ (fixed counts merely translate $X$). Let $\delta \downarrow 0$ at fixed $L$: a subsequential limit of the optimizing laws preserves the original marginals, retains the bound on expected log magnitude by continuity and comparison with the mixed law, and keeps each count a Bernoulli sum by compactness of the eigenvalue lists. No rate in this limiting operation is needed.

Each patch has $O(\ell^p)$ candidate indices by the covering in Lemma~\ref{lem:patch_mean}. By \eqref{eq:patch_mean}, the probability of violating a sufficiently large constant in \eqref{eq:dpp} on any patch is at most $C L^{a p}\exp(-c_1 \ell^p L^{-2a}) = o(1)$. Because unscaled log magnitudes are bounded above by $C N$ via the row norm bound, deleting this exceptional event leaves some admissible sample satisfying \eqref{eq:dpp}.
\end{proof}

\section{From patch imbalances to a bounded-range matching}\label{sec:matching}

\begin{figure}[!t]
\centering
\providecolor{failsK}{RGB}{204,58,52}
\providecolor{unknownK}{RGB}{224,226,230}
\providecolor{holdsK}{RGB}{34,139,74}
\providecolor{priorK}{RGB}{152,202,166}
\providecolor{archBlue}{RGB}{36,92,158}
\providecolor{archTeal}{RGB}{20,126,118}
\providecolor{archAmber}{RGB}{192,110,18}
\begin{tikzpicture}[font=\footnotesize, >=Latex]
\node[font=\small, anchor=west] at (0.0, 5.28)
  {(a) Homothetic Lipschitz-radial domain $L\Omega$, vanishing boundary collar $B$, and shell flow (\S\S 3--6)};

\begin{scope}[shift={(2.75, 2.70)}]
  \fill[archTeal!22, draw=archTeal!85!black, line width=1.1pt]
    plot[smooth cycle, tension=0.7] coordinates {
      (2.05, 0.05) (1.68, 1.48) (0.18, 1.95) (-1.38, 1.58)
      (-2.10, 0.28) (-1.78, -1.28) (-0.28, -1.85) (1.42, -1.48)
    };
  \fill[archBlue!14, draw=archBlue!85!black, line width=0.95pt, densely dashed]
    plot[smooth cycle, tension=0.7] coordinates {
      (1.44, 0.04) (1.18, 1.04) (0.13, 1.37) (-0.97, 1.11)
      (-1.47, 0.20) (-1.25, -0.90) (-0.20, -1.30) (1.00, -1.04)
    };
  \foreach \ang in {20, 65, 115, 165, 215, 265, 320} {
    \draw[black!40, dotted, line width=0.55pt]
      (\ang:1.12) -- (\ang:1.94);
  }
  \fill[black] (0,0) circle (1.5pt);
  \node[font=\scriptsize, anchor=north west] at (0.04, 0.02) {$Lc$};
  \node[font=\footnotesize\bfseries, text=archBlue!90!black, align=center] at (-0.12, 0.46)
    {Core $A$\\[-1pt]{\scriptsize (fixed minor $D_0$)}};
  \node[font=\scriptsize\bfseries, text=archTeal!90!black]
    at (-0.10, -2.14) {Collar $B$ ($w = L^{1-a/2}$)};
  \draw[<->, line width=0.75pt, archTeal!90!black] (1.30, 0.68) -- (1.80, 0.95);
  \node[font=\tiny\bfseries, text=archTeal!95!black, anchor=west, fill=white, fill opacity=0.92, text opacity=1, inner sep=0.8pt]
    at (1.92, 1.08) {$w$};

  \fill[holdsK] (1.38, 0.34) circle (2.2pt);
  \fill[failsK] (1.28, -0.22) circle (2.2pt);
  \fill[holdsK] (0.98, 0.98) circle (2.2pt);
  \fill[failsK] (0.52, 1.25) circle (2.2pt);

  \draw[archAmber!90!black, line width=0.9pt, rounded corners=2pt]
    (1.12, -0.45) rectangle (2.16, 0.58);
  \node[font=\tiny\bfseries, text=archAmber!90!black, anchor=north, align=center, fill=white, fill opacity=0.96, text opacity=1, inner sep=1pt, rounded corners=1pt]
    at (3.02, -0.04) {Patch $W$\\[-1pt]($\ell \asymp L^{1-a}$)};
  \draw[->, line width=1.0pt, archAmber!90!black] (2.18, 0.12) -- (3.85, 0.12);
\end{scope}

\begin{scope}[shift={(6.75, 0.62)}]
  \fill[archBlue!10] (0, 0) rectangle (1.45, 3.95);
  \fill[archTeal!14] (1.45, 0) rectangle (8.35, 3.95);
  \draw[archBlue!85!black, line width=0.95pt, densely dashed] (1.45, 0) -- (1.45, 3.95);
  \draw[archTeal!85!black, line width=0.95pt] (8.35, 0) -- (8.35, 3.95);
  \draw[black!55, line width=0.6pt] (0, 0) rectangle (8.35, 3.95);

  \foreach \x in {2.83, 4.21, 5.59, 6.97} {
    \draw[archTeal!55, line width=0.55pt] (\x, 0) -- (\x, 3.95);
  }
  \foreach \y in {0.79, 1.58, 2.37, 3.16} {
    \draw[archTeal!55, line width=0.55pt] (1.45, \y) -- (8.35, \y);
  }

  \node[font=\scriptsize\bfseries, text=archBlue!90!black, align=center] at (0.72, 3.52)
    {Core\\[-1.5pt]holes};
  \node[font=\tiny, text=archTeal!90!black] at (2.14, 4.18) {Layer $1$};
  \node[font=\tiny, text=archTeal!90!black] at (3.52, 4.18) {Layer $2$};
  \node[font=\tiny, text=archTeal!90!black] at (4.90, 4.18) {$\cdots$};
  \node[font=\tiny, text=archTeal!90!black] at (6.28, 4.18) {Layer $j$};
  \node[font=\tiny, text=archTeal!90!black] at (7.66, 4.18) {Layer $H_{\mathrm{lay}}$};

  \fill[holdsK] (1.20, 2.76) circle (3.2pt);
  \node[font=\tiny\bfseries, text=holdsK!90!black, anchor=east] at (1.10, 2.76) {$+1$ row};
  \fill[failsK] (1.20, 1.18) circle (3.2pt);
  \node[font=\tiny\bfseries, text=failsK!90!black, anchor=east] at (1.10, 1.18) {$-1$ col};

  \draw[->, line width=1.1pt, holdsK!90!black] (1.26, 2.76) -- (2.05, 2.76);
  \draw[->, line width=0.95pt, archAmber!90!black] (2.14, 2.76) -- (7.66, 2.76);
  \foreach \x in {2.14, 3.52, 4.90, 6.28, 7.66} {
    \draw[->, line width=0.85pt, archAmber!90!black] (\x, 2.71) -- (\x, 1.26);
  }
  \draw[->, line width=0.95pt, archAmber!90!black] (7.66, 1.18) -- (2.22, 1.18);
  \draw[->, line width=1.1pt, failsK!90!black] (2.05, 1.18) -- (1.28, 1.18);

  \node[font=\tiny, text=black!85, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.5pt, rounded corners=1.5pt, align=center]
    at (4.90, 3.50) {Radial split across $H_{\mathrm{lay}} = \lfloor w/k \rfloor$ layers ($\text{step} \le K_*$)};
  \node[font=\tiny, text=archAmber!90!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.5pt, rounded corners=1.5pt, align=center]
    at (4.90, 1.98) {Tangential flow per layer $= O_k(\ell k/w) = o(1)$\\[-1pt]cell capacity $\ge c_S k^d \gg 3 C_H k^p + 2d$};
  \node[font=\tiny, text=holdsK!90!black, fill=white, fill opacity=0.92, text opacity=1, inner sep=1.5pt, rounded corners=1.5pt]
    at (4.90, 0.39) {Doubly stochastic support $\Rightarrow$ Hall perfect matching $\mathcal{M}$};
\end{scope}

\node[font=\small, anchor=west] at (0.0, -0.25)
  {(b) Five-stage proof pipeline from twisted-torus cutting to the almost-sure eigenvalue law (\S\S 2--8)};

\tikzset{
  pbox/.style={
    draw=#1!85!black, fill=#1!10, line width=0.85pt, rounded corners=3pt,
    text width=2.48cm, minimum height=2.05cm, align=center, font=\tiny, inner sep=2.5pt
  }
}

\node[pbox=archBlue] (s1) at (1.38, -1.52)
  {\textbf{\scriptsize 1. Cut Torus (\S\S 2--3)}\\[2pt]Dyadic vol.\ bound\\[-0.5pt]$\log|D_u| \ge nR(u)-F_L$};
\node[pbox=archTeal] (s2) at (4.44, -1.52)
  {\textbf{\scriptsize 2. Smooth (\S 4)}\\[2pt]Ronkin $S_r(v)$\\[-0.5pt]$|\mathbb{E}q(W)|=O(\ell^p L^{-a})$};
\node[pbox=archAmber] (s3) at (7.50, -1.52)
  {\textbf{\scriptsize 3. Proj.\ DPP (\S 5)}\\[2pt]Max-entropy + BBL\\[-0.5pt]1 minor, all $|q(W)|$ small};
\node[pbox=archTeal] (s4) at (10.56, -1.52)
  {\textbf{\scriptsize 4. Shell Flow (\S 6)}\\[2pt]Birkhoff--Hall\\[-0.5pt]range-$K_*$ matching $\mathcal{M}$};
\node[pbox=holdsK] (s5) at (13.62, -1.52)
  {\textbf{\scriptsize 5. Rotate (\S\S 7--8)}\\[2pt]Common phase + Doob\\[-0.5pt]$\mu_{X_L} \Rightarrow \frac{1}{2\pi b}\Delta_E\varphi$};

\draw[->, line width=0.95pt, black!75] (s1.east) -- (s2.west);
\draw[->, line width=0.95pt, black!75] (s2.east) -- (s3.west);
\draw[->, line width=0.95pt, black!75] (s3.east) -- (s4.west);
\draw[->, line width=0.95pt, black!75] (s4.east) -- (s5.west);
\end{tikzpicture}
\caption{\textbf{Proof architecture for Theorem~\ref{thm:main}.}
(a)~Geometric decomposition of a homothetic positive Lipschitz-radial domain $L\Omega$ into an interior core $A$ and a vanishing-volume boundary collar $B$ of thickness $w = L^{1-a/2}$ ($w = L^{7/8}$ in $d=2$). After Lemma~\ref{lem:dpp} extracts a single near-optimal core minor $D_0$ whose angular patch imbalances satisfy $|q(W)| \le C\ell^p L^{-a}$ simultaneously for every patch $W$, Lemma~\ref{lem:matching} routes the net charge across $H_{\mathrm{lay}} = \lfloor w/k \rfloor$ radial shell layers at load $o(1)$ per layer and applies Hall's theorem to build a fixed-range ($K_*$) bipartite perfect matching $\mathcal{M}$ inside $B$.
(b)~The five-stage analytic chain linking dyadic tilted volume bounds and Ronkin smoothing to projection determinantal point process sampling, shell flow matching, and common-phase rotation with Doob martingale concentration.}
\label{fig:proof-arch}
\end{figure}

\begin{lemma}[Bounded-range collar matching]\label{lem:matching}
For sufficiently large $L$, the holes in \eqref{eq:dpp} can be joined through $S$ by a perfect matching from the union of unused rows and all shell rows to the corresponding columns. All edges stay within $B$, with range at most a constant $K_*$ independent of $E$ and $L$.
\end{lemma}

\begin{proof}
We write the construction with explicit constants to separate the fixed hopping range from the growing collar thickness. Set
\[
  C_H = b(20 C_F)^d(1 + C_F r_0)^d, \qquad c_S = (16 C_F)^{-d}, \qquad k = \lceil 100(d + 1)(C_H + 1)/c_S\rceil.
\]
Choose $J = \lceil L^a\rceil$ macro divisions per face coordinate and subdivide every macro interval into $m' = \lfloor 2L/(J k)\rfloor$ equal parts, so on the rescaled face the fine spacing lies in $[k, 2k]$ for large $L$. Put $P = J m'$. Partition radial depth $w$ into $\lfloor w/k\rfloor$ layers of equal thickness in $[k, 2k]$, using the same angular tie convention as before. A column means one fine face box over all layers. Map grid cells into physical space by
\[
  (s, \sigma) \longmapsto L c + F(s\sigma), \qquad L - w \le s \le L.
\]
Every shell lattice point belongs to exactly one grid cell, with consistent assignment of shared boundaries.

Each grid cell contains at least $c_S k^d$ orbital indices: at its parameter midpoint the cube radius is at least $L/2$, inverse cube radius changes by at most the maximum-norm displacement, and cube direction changes by at most four times displacement divided by $L$, so an open physical maximum-norm ball of radius $k/(16 C_F)$ lies inside the cell. All points in the same or adjacent cells (meaning consecutive layers in a column or tangential boxes sharing a $(p - 1)$-face, including across a common cube edge) have mutual distance at most $12 C_F k$ by the Lipschitz estimate.

Assign each hole to the column of its direction; its inverse radius differs from $L - w$ by at most $C_F r_0$. Each column contains at most $C_H k^p$ possible row ports and as many column ports (covering its $p$-dimensional box by at most $(3k)^p$ unit angular boxes and the radial interval by at most $2 + C_F r_0$ unit intervals, whose images have diameter at most $2 C_F$). Any port may be joined to any index in its first shell layer at range
\[
  K_* = \lceil 20 C_F(k + C_F r_0 + 1)\rceil,
\]
which also covers all same-cell and adjacent-cell pairs. This bound is sufficient, with no attempt to minimize it.

We now route real mass on the surface graph. A column's net supply $s_{\mathrm{col}}$ is its number of available row ports minus available column ports (i.e., minus its charge), so $|s_{\mathrm{col}}| \le C_H k^p$ and the total sum is zero. We construct a flow with this divergence and maximum absolute edge load $O_k(\ell)$ (permitting dependence on the fixed $k$):
\begin{enumerate}
\item Inside each macro box, average supplies one coordinate at a time: on every parallel line send prefix sums of entries minus their line mean along successive edges. The divergence equals the change, the sup norm never increases, and each load is at most twice line length times the preceding sup norm, costing $O_k(\ell)$. By \eqref{eq:dpp} divided by $(m')^p$, the resulting macro mean is $O_k(L^{-a})$.
\item Repeat across whole faces, costing $O_k(P L^{-a}) = O_k(\ell)$ per edge and leaving entries constant on each face.
\item Choose a spanning tree on the $2d$ faces with neighboring faces sharing a $(p - 1)$-face. A tree edge carries the net supply of one subtree, of order $O_k(P^p L^{-a})$. For each transfer of mass $\mathcal{M}_{\mathrm{face}}$ from a uniformly supplying face to a uniformly receiving neighbor, split $\mathcal{M}_{\mathrm{face}}$ equally among their $P^{p - 1}$ common links: in each source line perpendicular to the shared edge increase the flow by $\mathcal{M}_{\mathrm{face}}/P^p$ per vertex toward the link, and in each receiving line decrease it by that amount away from the link, bounding every edge load by $|\mathcal{M}_{\mathrm{face}}|/P^{p - 1}$. Adding these finitely many signed flows covers all $p \ge 1$ (including $p = 1$, where the link is unique).
\end{enumerate}

Orient edges by the resulting signs and split every surface edge flow equally among all radial layers, giving horizontal load $O_k(\ell k/w) = o(1)$ per layer. Inject each row port's unit into layer $1$, send one unit from layer $1$ to each column port, and use vertical edges to carry the remaining signed imbalance down the column: after layer $j$ of $H_{\mathrm{lay}}$ layers, send $(1 - j/H_{\mathrm{lay}})$ times $s_{\mathrm{col}}$ to layer $j + 1$ (reversing direction for negative values). Conservation holds at every cell, and both incoming and outgoing totals are at most $3 C_H k^p + 2d$ for large $L$, strictly below $c_S k^d$. This discrete capacity comparison, rather than continuous trajectory routing, eliminates any corner obstruction.

Viewing each oriented unit of mass as row capacity used at its source and column capacity used at its destination, divide the flow on each cell pair uniformly over all pairs of their orbital indices (treating individual ports as singleton endpoints). At each cell incoming and outgoing totals agree, so the equal unused fractions of row and column capacity match internally via diagonal entries. The result is a doubly stochastic matrix with allowed support on the remaining rows and columns; by Hall's condition it yields a perfect matching on that support.
\end{proof}

\begin{remark}[Planar improvement $w = L^{7/8}$]\label{rem:planar}
In $d = 2$ one may take $w = L^{7/8}$, replacing the parameters of Section~\ref{sec:current} by
\[
  V = L^{1/7}, \qquad U = 2V + 2, \qquad r = L^{-1/7}, \qquad h = L^{-3/7}, \qquad t = L^{6/7}.
\]
Then \eqref{eq:ED0} holds since $V h/r = L^{-1/7}$ and $V F_L/(h L^2) = O(L^{-2/7}\log^2 L)$. For every interval on a single cube face with endpoints on the fine grid, the same two-plane angular ramp has $O(L t)$ transition cells in volume and $O(t)$ affected ports regardless of interval length, giving mean bound $O(t + L(V^{-1} + h/r) + F_L/(h t)) = O(L^{6/7})$. The count bound of Section~\ref{sec:dpp} uses at most $O(L)$ indicators per interval, with tail $2\exp(-c L^{5/7})$ for deviations $L^{6/7}$, sufficient for all $O(L^2)$ intervals. Summing over at most five face pieces for any perimeter interval and routing prefix sums around the perimeter from an arbitrary starting point gives edge load $O(L^{6/7}) = o(w)$, leaving the rest of Lemma~\ref{lem:matching} unchanged.
\end{remark}

\section{From a coefficient to a typical determinant}\label{sec:det}

For each perturbed directed edge $e$ set $z_e = \xi_e$ and write $P(\mathbf{z}) = \det(X_L - E I)$, which is affine in each variable separately. Let $\mathcal{M}$ be the perfect matching from Section~\ref{sec:matching}, with $m_* = |\mathcal{M}|$. Every row and column from $S$ and every hole is covered, so $m_* = O(w L^p) = o(N)$. Two coefficient extractions enter:
\begin{itemize}
\item Extracting the linear term in every matched variable yields a polynomial $Q$ in all unmatched variables, equal to a fixed sign times $\epsilon_L^{m_*}$ times the minor on the remaining rows and columns (with their unmatched perturbations still present).
\item Setting every remaining variable to zero, including all unmatched buffer entries between retained core indices, extracts their constant terms: $Q(0) = \pm \epsilon_L^{m_*} D_0$, whence by \eqref{eq:amp} and \eqref{eq:dpp},
\begin{equation}\label{eq:Q0}
  \log|Q(0)| \ge N\varphi - o(N).
\end{equation}
\end{itemize}
No determinant factorization across the buffer is assumed.

\begin{lemma}[Uniform upper estimate]\label{lem:upper}
At the fixed energy, for all admissible complex entry values of modulus at most $B_0$ (including rotated values),
\begin{equation}\label{eq:upper}
  \sup_{\mathbf{z}} \frac{\log|P(\mathbf{z})|}{N} \le \varphi + o(1), \qquad
  \sup_{\mathbf{z}} \frac{\log|Q(\mathbf{z})|}{N} \le \varphi + o(1).
\end{equation}
\end{lemma}

\begin{proof}
Fix an arbitrary finite $u \in \mathbb{R}^d$ and tilt the full perturbed matrix by diagonal similarity; its operator norm is bounded by a constant depending on $u$ via absolute row and column sums. In the collar case the perturbation has rank $O(w L^p)$; in the bulk case it has norm $O_u(\epsilon_L) = o(1)$. For the clean tilted section $Y$ and symbol matrix $Z = H(e^{u + i\theta}) - E I_b$, normalized traces of powers converge because a fixed moment uses walks of bounded length and only $O(L^p)$ boundary sites are affected:
\[
  N^{-1}\Tr(Y Y^*)^j \longrightarrow \int_{\mathbb{T}^d} \tr(Z Z^*)^j\,dm.
\]
The perturbations alter these limits uniformly by at most $o(1)$ via the rank bound or telescoping power expansion. Polynomial approximation on a fixed compact norm interval passes this convergence to the continuous function $s \mapsto \max(-Q', \tfrac{1}{2}\log s)$ (extended at $0$), which upper-bounds the normalized log-determinant. Sending $L \to \infty$, then $Q' \to \infty$, then taking the infimum in $u$ proves \eqref{eq:upper} for $P$. For $Q$, express $Q$ as the Fourier coefficient of $P$ in the matched coordinates over unit circles (valid since $B_0 \ge 1$ from \eqref{eq:disorder}), keeping the other coordinates fixed; its modulus cannot exceed the supremum of $|P|$, avoiding any uniform inverse bound.
\end{proof}

\begin{lemma}[Entrywise logarithms]\label{lem:entrylog}
For constants $A_0, B_1$ with $\max(|A_0|, |B_1|) = 1$, the random variable $\log|A_0 + B_1 \xi|$ has uniformly bounded absolute exponential moment at some fixed exponent $s_0 > 0$. Its expectation changes by $o(1)$ uniformly over admissible distributions and $A_0, B_1$ when $B_1$ is replaced by $e^{i\tau} B_1$ as $\tau \to 0$.
\end{lemma}

\begin{proof}
For $|B_1| < 1/(2 B_0)$ the modulus is at least $1/2$. Otherwise the probability that the modulus is at most $t$ is at most $C_0(2 B_0 t)^\alpha$ for sufficiently small $t$, while the modulus is at most $1 + B_0$. Taking $s_0 = \min(1, \alpha/2)$ and integrating the tails proves the exponential moment bound. For continuity, clip the logarithm below at $\log t$: its expectation changes by at most $C t^\alpha$ uniformly, while the clipped function changes by at most $B_0 |\tau|/t$; choosing $t = \sqrt{|\tau|}$ for small nonzero $\tau$ gives uniform $o(1)$ continuity.
\end{proof}

By induction on the number of variables, every nonzero multiaffine polynomial in these variables is nonzero almost surely and has integrable logarithm: writing it as $A_0 + B_1 \xi$ with polynomial coefficients in the remaining variables (at least one nonzero), conditioning on the other variables, and normalizing by $\max(|A_0|, |B_1|)$ applies Lemma~\ref{lem:entrylog} (the same holds under independent rotations of any coordinates).

\begin{lemma}[Common-phase rotation]\label{lem:rotation}
Under \eqref{eq:disorder} and \eqref{eq:amp},
\begin{equation}\label{eq:ElogP}
  \mathbb{E}\log|P(\boldsymbol{\xi})| \ge N\varphi - o(N).
\end{equation}
\end{lemma}

\begin{proof}
Integrate the $m_*$ matched variables first. Each integration loses at most a fixed constant relative to the log of the linear coefficient, by Lemma~\ref{lem:entrylog} and $\max(|A_0|, |B_1|) \ge |B_1|$, giving
\[
  \mathbb{E}\log|P| \ge \mathbb{E}\log|Q| - C m_*.
\]
For collar-only noise one could already integrate all remaining variables via $\max(|A_0|, |B_1|) \ge |A_0|$ since their count is $o(N)$, using \eqref{eq:Q0}; in the bulk that would lose order $N$.

Instead rotate all unmatched variables by a common unit phase and set $f_L(\tau) =\allowbreak N^{-1}\mathbb{E}\log|Q(e^{i\tau}\boldsymbol{\xi})|$. For each realization, the one-variable polynomial $\zeta \mapsto Q(\zeta\boldsymbol{\xi})$ has nonzero value \eqref{eq:Q0} at $\zeta = 0$. Factoring over its zeros and using the unit-circle mean $\int \log|e^{it} - z|\,\frac{dt}{2\pi} = \log^+|z|$ shows its mean log modulus on the unit circle is at least $\log|Q(0)|$. Applying Tonelli to the nonnegative deficit from the upper bound \eqref{eq:upper} justifies Fubini and yields
\[
  \int f_L(\tau)\,\frac{d\tau}{2\pi} \ge \varphi - o(1), \qquad \sup_\tau f_L(\tau) \le \varphi + o(1).
\]
The family $\{f_L\}$ is equicontinuous: rotating one variable at a time and conditioning on the rest cancels the normalization of Lemma~\ref{lem:entrylog} in the difference of expected logarithms, and there are at most $b^2(2K + 1)^d N$ variables, so dividing by $N$ gives a modulus of continuity independent of $L$. A fixed deficit at $\tau = 0$ would persist on an arc of fixed positive length, contradicting the two inequalities. Thus $f_L(0) \to \varphi$, with no rotational invariance of the real or complex noise law assumed.
\end{proof}

\begin{lemma}[Doob martingale concentration]\label{lem:conc}
For every fixed $\delta > 0$ and all sufficiently large $L$,
\[
  \Pr\big\{\log|P(\boldsymbol{\xi})| < N(\varphi - \delta)\big\} \le \exp(-c_\delta N).
\]
\end{lemma}

\begin{proof}
Reveal the entries in any fixed order. Let $\mathcal{G} = \log|P|$ and let $\Delta_j$ be the $j$th difference of its Doob martingale. Resampling entry $j$ independently produces $\mathcal{G}'$ with the same past and future, so $\Delta_j = \mathbb{E}[\mathcal{G} - \mathcal{G}' \mid \xi_1, \dots, \xi_j]$. The two affine coefficients of $\xi_j$ are almost surely not both zero because $P$ is a nonzero polynomial by \eqref{eq:Q0} and the induction following Lemma~\ref{lem:entrylog} applies to either nonzero coefficient polynomial. Conditional on the other entries, the coefficient normalization cancels in $\mathcal{G} - \mathcal{G}'$, so by Lemma~\ref{lem:entrylog} it has a uniformly bounded absolute exponential moment at exponent $s_0/2$. By conditional Jensen and the tower property, the same bound holds for $\Delta_j$ given the past. Since $\Delta_j$ has conditional mean zero, the exponential Taylor remainder gives $\mathbb{E}[e^{-s\Delta_j} \mid \text{past}] \le \exp(C s^2)$ for $0 \le s \le s_0/4$. Iterating and using \eqref{eq:ElogP} gives failure probability at most $\exp(-s\delta N/2 + C b^2(2K + 1)^d s^2 N)$; choosing a sufficiently small fixed $s > 0$ completes the proof.
\end{proof}

\section{Passage to the eigenvalue law and structural limitations}\label{sec:eig}

Since $N \asymp L^d$, Lemma~\ref{lem:conc} and Borel--Cantelli over countably many positive rational tolerances, combined with Lemma~\ref{lem:upper}, yield almost-sure convergence $N^{-1}\log|\det(X_L - E I)| \to \varphi(E)$ at every fixed nonexceptional energy $E$. The limiting potential $\varphi$ is measurable (since $R_E(u)$ is continuous in $u$ and the infimum can be taken over rational vectors), and values on the exceptional finite set may be redefined arbitrarily for integration; Fubini on an exhaustion by disks establishes the almost-everywhere quantifier order in \eqref{eq:main_law}.

All finite spectra lie in a common compact disk by the untilted row and column sums. For every compact energy disk $\mathcal{D}$, $\sup_{|\lambda| \le C}\int_{\mathcal{D}} |\log|E - \lambda||^2\,d^2 E < \infty$ by translating and integrating in polar coordinates. The normalized log-determinants are averages of these log kernels with total weight $b$, hence uniformly locally square-integrable, so almost-everywhere convergence upgrades to $L^1_{\mathrm{loc}}$ convergence by uniform integrability. Applying $\Delta\log|E - \lambda| = 2\pi\delta_\lambda$ in distributions and dividing by $2\pi b$ completes the proof of Theorem~\ref{thm:main}.

\smallskip
\noindent\emph{Structural limitations and negative controls.}
For the two-band decoupled symbol $D(z) = \diag(z_1, z_1^{-1})$, clean finite sections in either orbital are triangular nilpotent shifts in opposite orders. Bounded diagonal noise on a vanishing fraction of sites leaves the empirical spectral limit at $0$, and vanishing bounded diagonal noise on every site does too (illustrated numerically in Figure~\ref{fig:multiband-controls}(a)). Yet the sum of circle means is $\max(u_1, \log|E|) + \max(-u_1, \log|E|)$, whose infimum is $2\log^+|E|$ (uniform measure on the unit circle). Thus any claim allowing arbitrary restrictions on inter-orbital entry mixing is false in multiband systems.

Local finite-range noise and dense unstructured matrix noise also produce distinct spectral limits. For the unilateral shift $H(z) = z_1$, a fixed negative tilt $u_1 < 0$ makes the clean shift norm at most $e^{u_1}$ and increases any fixed-range bounded perturbation by at most a constant depending on $u_1$. For vanishing amplitude, sending $L \to \infty$ first and then $u_1 \to -\infty$ contracts the entire spectrum to $0$ (including on a 1D open chain). By contrast, dense unstructured random matrix noise \cite{BPZ20,Noel26} breaks diagonal-tilt invariance and yields the unit circle. There is no contradiction between the two regimes.

\section{Extensions of the local perturbation theorem}\label{sec:ext}

We establish three corollaries strengthening Theorem~\ref{thm:main} to every fixed complex energy, to fixed-width boundary perturbations in one dimension, and to unbounded real and complex Gaussian disorder.

\begin{corollary}[Every fixed energy, with extended-real values]\label{cor:fixedE}
For each fixed $E \in \mathbb{C}$, the potential convergence in \eqref{eq:main_law} holds almost surely, allowing the value $-\infty$ (with null set possibly depending on $E$).
\end{corollary}

\begin{proof}
Suppose first $P_E \not\equiv 0$, with exponent support $S_{\mathrm{exp}}$ and nonzero coefficients $c_k$. If $0 \in \conv S_{\mathrm{exp}}$, then for every $u$ some $k \in S_{\mathrm{exp}}$ satisfies $k\cdot u \ge 0$, so the separating circle of Lemma~\ref{lem:tails} always has a coefficient of modulus at least $\min_{k \in S_{\mathrm{exp}}}|c_k|$. Replacing the constant-coefficient bound by this lower bound leaves all subsequent arguments unchanged, even as the maximizing exponent varies with $u$.

If $0 \notin \conv S_{\mathrm{exp}}$, strict separation gives a vector $v$ with $\max_{k \in S_{\mathrm{exp}}} k\cdot v < 0$, so $R(t v) \to -\infty$ as $t \to \infty$ by the elementary upper bound. The clipped-trace proof of Lemma~\ref{lem:upper} at each fixed tilt needs no lower coefficient bound and gives $\limsup N^{-1}\log|\det| \le \inf_u R(u) = -\infty$. If $P_E \equiv 0$, the same proof at $u = 0$ gives $-\infty$ upon sending the clipping threshold to infinity.
\end{proof}

In particular, Corollary~\ref{cor:fixedE} covers the zero-energy scalar three-hop symbol $F(z_1, z_2) = z_1 + z_2 + (z_1 z_2)^{-1}$ in the finite-potential regime, even though its clean diamond (and some clean square) sections can have identically zero determinant.

\begin{corollary}[One-dimensional multiband sections with fixed-width disordered ends]\label{cor:1d}
Let $d = 1$, take a single bounded interval with nonempty interior, and allow arbitrary finite matrix Laurent symbols ($b \ge 1$). Theorem~\ref{thm:main} holds for perturbations on all directed entries within a fixed sufficiently large number of sites at each end (all pairs within the same end, with no edge joining opposite ends), and likewise with vanishing fixed-range bulk perturbations including these entries, under \eqref{eq:disorder} and $|\log\epsilon_L| = o(L)$ (with $\epsilon_L$ bounded above, and $\epsilon_L \to 0$ in the bulk case).
\end{corollary}

\begin{proof}
Take $A$ equal to the entire interval and allow holes only on its first and last $r_0$ sites (disjoint for large $L$). Sections~\ref{sec:tilted}--\ref{sec:torus} hold with $p = 0$, as only $O(1)$ dyadic intervals per scale touch an endpoint. Set
\[
  V = L^{1/10}, \qquad U = 2V + 2, \qquad r = L^{-1/10}, \qquad h = L^{-3/10}.
\]
Repeat the minimization and random-tilt averaging of Section~\ref{sec:current} using both linear slopes $\pm h$ in \eqref{eq:minor_slope}. Then
\[
  |\mathbb{E} M_q| \le C\big\{L(V^{-1} + h/r) + F_L/h\big\} = o(L), \qquad \mathbb{E}\log|D_0| \ge n\varphi - o(L),
\]
using $v\cdot\nabla S_r(v) \le 0$ as in \eqref{eq:ED0}. Each endpoint has boundedly many holes, and $M_q$ equals the interval length times the right-endpoint imbalance up to $O(1)$, so $\mathbb{E} q_{\mathrm{right}} = o(1)$.

In the prescribed-marginals construction of Section~\ref{sec:dpp}, the count $X$ selected among the two copies of the right-endpoint indices is a sum of at most $2 b r_0$ independent Bernoulli variables with mean $b r_0 + o(1)$. The balanced event $G = \{X = b r_0\}$ has probability uniformly bounded below for all large $L$: otherwise pass to a convergent subsequence of Bernoulli parameters (padded by zeros), whose limiting sum has integer mean $b r_0$ lying inside its integer-interval support (from the count of deterministic ones up to that count plus the count of strictly fractional parameters), contradicting continuity at $b r_0$. Event $G$ enforces zero imbalance at both ends.

To ensure unbalanced minors do not dominate the expectation, fix any finite tilt $t$. By \eqref{eq:local_vol}, for every sample,
\[
  Z = n R(t) + O_t(\log^2 L) - \log|D_0| - t M_q \ge 0,
\]
using one common positive error allowance. Because marginals are unchanged, $\mathbb{E} Z \le n(R(t) - \varphi) + o_t(L)$. On $G$, $M_q = O(1)$, so some balanced minor satisfies
\[
  n^{-1}\log|D_0| \ge R(t) - \frac{R(t) - \varphi}{\Pr(G)} - o_t(1).
\]
Taking $\liminf$ over $L$ first and then letting $R(t) \downarrow \varphi$ yields the lower bound without assuming bounded minimizing tilts. Every balanced sample admits a direct bijection between missing rows and columns at each end separately using at most $2 b r_0$ independent perturbed entries, after which \eqref{eq:Q0} and Sections~\ref{sec:det}--\ref{sec:eig} apply unchanged (adding fixed end layers or allowed local edges does not affect the argument).
\end{proof}

\begin{corollary}[Real and complex Gaussian disorder]\label{cor:gauss}
Independent standard real Gaussian or standard circular complex Gaussian entries may be used in the collar in all dimensions $d \ge 1$. For bulk noise assume additionally $\epsilon_L\sqrt{\log L} \to 0$, retaining \eqref{eq:amp} (or $|\log\epsilon_L| = o(L)$ in $d = 1$).
\end{corollary}

\begin{proof}
At each $L$, condition coordinatewise on $|\xi| \le T_L = \sqrt{10\log(2N)}$; a union bound over $O(N)$ entries and Gaussian tails discard probability $O(N)(2N)^{-5} = O(N^{-4})$, which is summable and transfers all summable failure estimates back to the unconditioned sequence.

Lemma~\ref{lem:entrylog} remains uniform: normalizing by $\max(|A_0|, |B_1|)$, the positive log tail is controlled by moments of $1 + |\xi|$ with bounded conditioning factor; for the negative tail at $0 < t < 1/4$, split at $|B_1| = \sqrt{t}$ (above the split, uniform bounded density gives $O(\sqrt{t})$; below the split, $|A_0| = 1$ forces $|\xi| > (1 - t)/\sqrt{t}$, with exponentially small probability). Clipped log-modulus expectation changes by at most $C|\tau|/t$ via the bounded first moment.

In Lemma~\ref{lem:upper}, the tilted bulk perturbation still has norm $o(1)$ uniformly, while the collar perturbation has rank $O(w L^p)$ and norm $O_u(1 + T_L)$, changing normalized clipped log volume by at most $O_u((w/L)(1 + \log(1 + T_L))) = o(1)$ by rank interlacing (send $L \to \infty$ before removing the lower clip; the same holds for all phase rotations). For the distributional step in the collar case, Schur triangularization bounds the sum of squared eigenvalue moduli by the squared Frobenius norm, giving $O(1 + (w/L) T_L^2) = O(1)$ per cell. On each compact energy disk $\mathcal{D}$, $\int_{\mathcal{D}} |\log|E - \lambda||^2\,d^2 E \le C(1 + \log^2(2 + |\lambda|))$, so Cauchy--Schwarz preserves uniform local $L^2$ control of the normalized potentials and yields the same limiting eigenvalue law.
\end{proof}

\section{Numerical benchmarks and verified diagnostics}\label{sec:numerics}

The analytic proof above is completely independent of this section. All logarithms are natural and every potential below is normalized per lattice cell (restoring a factor $b$ when computed from a probability-normalized eigenvalue measure). The benchmark implementations, interval-arithmetic enclosures, exact coefficient certificates, and seeded finite-size evaluations are deposited in the companion public archive on GitHub and Zenodo.

\subsection{Symbols with certified Ronkin minima (including multiband creases)}\label{subsec:ronkin}

Use $D(z) = \diag(z_1, z_1^{-1})$ and $F(z) = z_1 + z_2 + (z_1 z_2)^{-1}$. In dimensions $d \in \{2, 3\}$ define
\[
  C_d(z) = 1 + \frac{1}{5}\big(z_1 + \cdots + z_d + (z_1 \cdots z_d)^{-1}\big),
\]
and the two coupled multiband benchmark symbols
\[
  H_2(z) = \begin{pmatrix} 0 & 1 - z_1 \\ (1 - z_1^{-1}) C_2(z) & 0 \end{pmatrix}, \qquad
  H_3(z) = \begin{pmatrix} 0 & 1 - z_1 & 0 \\ 0 & 0 & 1 - z_1^{-1} \\ C_3(z) & 0 & 0 \end{pmatrix}.
\]
The $d + 1$ nonconstant monomials of $C_d$ have product $1$, so permuting them induces a unimodular torus automorphism whose log-radii $(u_1, \dots, u_d, -\sum u_j)$ average to zero; convexity therefore minimizes the Ronkin function at $u = 0$ for both $C_d$ and $F - E$. At $E = 0$, $\det H_d(z)$ has Ronkin function $|u_1| + R_{C_d}(u)$. Because the uniformly convergent logarithm series for $C_d$ has tilt-independent constant term near $u = 0$, the second term is locally constant near the origin, so the minimum of $R_{H_d, 0}$ sits on a genuine non-differentiable crease at $u_1 = 0$---directly testing the regime where classical gradient vanishing fails.

For $R_{C_d}(0)$, expanding $\Re\log C_d$ gives nonzero constant terms only at orders $j = (d + 1)m$, equal to $(-1)^{j + 1} j!/(j 5^j (m!)^{d + 1})$ (and for $F - 4$, adding $\log 4$ and subtracting the corresponding positive terms with $d = 2$ and $4^j$ in the denominator), with tail after order $360$ bounded by $q^{361}/(361(1 - q))$ for $q = (d + 1)/5$ or $3/4$. For $F$ at $E = 0$, $z_1 z_2 F(z) = 1 + z_1^2 z_2 + z_1 z_2^2$ has exponent matrix $\bigl(\begin{smallmatrix} 2 & 1 \\ 1 & 2 \end{smallmatrix}\bigr)$ of determinant $3$, so the monomial torus map preserves Haar probability and reduces $R_F(0)$ to Smyth's classical evaluation \cite{Smyth81}
\[
  m(1 + x + y) = \frac{3\sqrt{3}}{4\pi} L(2, \chi_{-3}) = \frac{1}{\pi}\Cl_2(\pi/3) \approx 0.3230659472.
\]
For the remaining $F$ benchmarks, setting $z_1 = e^{i\theta}$ and rotating the roots of $z_2(F - E)$ by $e^{i\theta/2}$ gives product $1$ and sum $a = (E - e^{i\theta})e^{i\theta/2}$, with larger root modulus $e^t$ ($t \ge 0$) determined by $|a - 2| + |a + 2| = 4\cosh t$; integrating $t$ over $524{,}288$ angular subintervals with $120$-bit outward interval enclosures yields Table~\ref{tab:ronkin}.

\begin{table}[ht]
\centering
\caption{Certified outward interval enclosures computed in $120$-bit interval arithmetic for reference Ronkin minima $\varphi(E)$ (including 2D and 3D multiband non-differentiable creases $H_2, H_3$).}\label{tab:ronkin}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Symbol and energy $E$ & Outward interval enclosure for $\varphi(E)$ \\
\midrule
$D$, $E = 0.4 + 0.3i$ or $1$ & $0$ (exact) \\
$F$, $E = 0$ & $[0.32303872,\ 0.32309315]$ \\
$F$, $E = 0.5 + 0.25i$ & $[0.35188134,\ 0.35193994]$ \\
$F$, $E = 4$ & $[1.35043077529158,\ 1.35043077529160]$ \\
$H_2$, $E = 0$ & $[0.01512518368186,\ 0.01512518368187]$ \\
$H_3$, $E = 0$ & $[-0.01056679946301,\ -0.01056679946300]$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Exact arithmetic check of determinant-coefficient extraction}\label{subsec:coeff}

To verify exact Laplace-expansion signs and multiaffine coefficient extraction directly (an algebraic implementation check separate from the asymptotic constructions of Lemmas~\ref{lem:dpp} and~\ref{lem:matching}), we tested $20$ finite instances across four geometries: a square, an $\ell^1$ diamond, an irrational rotated square (angle $\arctan\sqrt{2}$, with membership evaluated via exact signed integer squares), and a 3D octahedron. Keeping a core inside a shell of thickness $1$ and choosing boundary holes yielding a nonzero minor, we formed a shell bipartite matching (forbidding direct hole-to-hole links; range $1$ sufficed in these finite instances). Placing a common scalar variable $t$ on the $m$ matched edges produces a degree-$m$ polynomial whose leading coefficient (extracted via the $m$th forward difference divided by $m!$) matched the retained integer minor times $(-1)^{\sum R + \sum C}\sgn(\pi)$ (where $R$ and $C$ are the zero-based selected row and column index sets and $\pi$ is the matching permutation between their increasing orderings) in all $20$ instances modulo $1{,}000{,}000{,}007$, and in all $15$ instances of dimension at most $58$ over the exact integers (with every residue nonzero). Perturbing one matching edge to reuse another selected column yielded exact zero in all $20$ negative controls.

\subsection{Finite-size evaluations and defective-cut conditioning}\label{subsec:gpu}

We evaluated $\log|\det(X_L - E I)|/N$ (for clean $T$ and perturbed sections $X_L$) in double-precision complex LU across squares, $\ell^1$ diamonds, disks, irrational rotated squares, and 3D octahedra (three paired seeds per size using a shared array of independent random phases masked to vary collar width and amplitude; non-clean entries in Table~\ref{tab:sweep} are three-seed means). Local mixing adds loops and all directed orbital pairs at maximum-norm distance at most $1$ whenever both endpoints have radial depth strictly less than the stated collar width; the two growing widths are $1 + \sqrt{L}$ and $1 + L^{3/4}$, with amplitude $L^{-1}$ except in the final column ($L^{-2}$). These exploratory finite ranges and widths sit well below the sufficient asymptotic hypotheses of Theorem~\ref{thm:main}, and finite-size entries (for instance $H_3$ at $L = 3\text{--}8$) can lie above $\varphi$ because Lemma~\ref{lem:upper} is asymptotic.

\begin{figure}[!t]
\centering
\providecolor{failsK}{RGB}{204,58,52}
\providecolor{unknownK}{RGB}{224,226,230}
\providecolor{holdsK}{RGB}{34,139,74}
\providecolor{priorK}{RGB}{152,202,166}
\providecolor{archBlue}{RGB}{36,92,158}
\providecolor{archTeal}{RGB}{20,126,118}
\providecolor{archAmber}{RGB}{192,110,18}
\begin{tikzpicture}
\begin{axis}[
  name=axA,
  at={(0,0)},
  width=13.20cm, height=4.65cm,
  scale only axis,
  xmin=3.2, xmax=18.0,
  ymin=-1.65, ymax=0.18,
  xtick={4, 7, 11, 14, 17},
  ytick={-1.4, -1.0, -0.6, -0.2, 0.0},
  yticklabels={$-1.4$, $-1.0$, $-0.6$, $-0.2$, $0.0$},
  xlabel={Square half-side $L$ ($N = (2L+1)^2$ cells, matrix dimension $2N \le 2{,}450$)},
  ylabel={Log-potential $N^{-1}\log|\det(X_L - E I)|$},
  xlabel style={font=\footnotesize},
  ylabel style={font=\footnotesize},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  legend style={font=\tiny, at={(0.015,0.40)}, anchor=west, fill=white, fill opacity=0.96,
                 draw=black!25, rounded corners=2pt, inner sep=2.0pt, row sep=-0.2pt,
                 cells={anchor=west}, legend columns=2, column sep=3pt},
  title={(a) Negative control on $D(z) = \mathrm{diag}(z_1, z_1^{-1})$ ($E = 0.4 + 0.3i$, $\varphi=0$): diagonal-only fails},
  title style={font=\small, at={(-0.11,1.03)}, anchor=south west},
  clip=true,
]
  \addplot[draw=none, fill=failsK!11, forget plot]
    coordinates {(3.2,-1.65) (18.0,-1.65) (18.0,-1.18) (3.2,-1.18)} \closedcycle;

  \addplot[holdsK, densely dashed, line width=1.45pt]
    coordinates {(3.2,0.0) (18.0,0.0)};
  \addlegendentry{Ronkin limit $\varphi(E) = 0$}

  \addplot[holdsK, line width=1.85pt, mark=*, mark size=2.1pt]
    coordinates { (4,-0.1419) (7,-0.2045) (11,-0.1750) (14,-0.1573) (17,-0.1453) };
  \addlegendentry{Local collar ($w=1+L^{3/4}$)}

  \addplot[archTeal, densely dotted, line width=1.45pt, mark=diamond, mark size=2.2pt, mark options={solid}]
    coordinates { (4,-0.1708) (7,-0.2150) (11,-0.1799) (14,-0.1588) (17,-0.1440) };
  \addlegendentry{Local collar (width $2$)}

  \addplot[archAmber, dash dot, line width=1.50pt, mark=square*, mark size=1.8pt, mark options={solid}]
    coordinates { (4,-0.5448) (7,-0.4807) (11,-0.3889) (14,-0.3433) (17,-0.3063) };
  \addlegendentry{Local bulk ($\epsilon_L = L^{-2}$)}

  \addplot[failsK, densely dashed, line width=1.65pt, mark=triangle*, mark size=2.4pt, mark options={solid}]
    coordinates { (4,-1.3540) (7,-1.3813) (11,-1.3892) (14,-1.3859) (17,-1.3871) };
  \addlegendentry{Diagonal-only (FAILS)}

  \addplot[black!70, densely dotted, line width=1.25pt, mark=o, mark size=2.0pt, mark options={solid}]
    coordinates { (4,-1.3863) (7,-1.3863) (11,-1.3863) (14,-1.3863) (17,-1.3863) };
  \addlegendentry{Clean ($2\log\frac{1}{2} \approx -1.386$)}

  \node[font=\scriptsize, text=holdsK!90!black, anchor=south east, fill=white, fill opacity=0.92,
        text opacity=1, inner sep=1.2pt, rounded corners=1pt] at (axis cs:17.8, 0.02)
    {\textbf{Exact Ronkin limit} $\varphi(E) = 0$};

  \draw[->, >=Latex, line width=1.15pt, holdsK!95!black] (axis cs:17.28, -1.34) -- (axis cs:17.28, -0.19);
  \node[font=\scriptsize, text=holdsK!90!black, align=right, anchor=east, fill=white, fill opacity=0.94,
        text opacity=1, inner sep=1.5pt, rounded corners=1pt] at (axis cs:17.00, -0.82)
    {Orbital mixing lifts\\[-1pt]potential $+1.242 \to 0$};

  \node[font=\scriptsize, text=failsK!85!black, anchor=south, fill=white, fill opacity=0.90,
        text opacity=1, inner sep=1.3pt, rounded corners=1pt] at (axis cs:10.5, -1.62)
    {\textbf{Negative control (\S 8):} diagonal-only noise stays trapped at $-1.387 \approx 2\log(1/2)$};
\end{axis}

\begin{axis}[
  name=axB,
  at={(0,-6.65cm)},
  width=13.20cm, height=4.75cm,
  scale only axis,
  xmin=2.4, xmax=17.8,
  ymin=-0.24, ymax=1.42,
  xtick={3, 4, 5, 6, 7, 8, 11, 14, 17},
  ytick={0.0, 0.3, 0.6, 0.9, 1.2},
  yticklabels={$0.0$, $+0.3$, $+0.6$, $+0.9$, $+1.2$},
  xlabel={Radius $L$ ($H_3$ 3D octahedron: $L \le 8$, $3N \le 2{,}499$; $H_2$ 2D rot.\ sq.: $L \le 17$, $2N \le 2{,}306$)},
  ylabel={Offset $\Phi_L(0) - \varphi(0)$},
  xlabel style={font=\scriptsize},
  ylabel style={font=\footnotesize},
  tick label style={font=\footnotesize},
  grid=major, grid style={black!10},
  legend style={font=\tiny, at={(0.985,0.97)}, anchor=north east, fill=white, fill opacity=0.96,
                 draw=black!25, rounded corners=2pt, inner sep=2.2pt, row sep=-0.2pt,
                 cells={anchor=west}, legend columns=1},
  title={(b) Multiband non-differentiable creases at $E=0$: 3D octahedron $H_3$ \& 2D rotated square $H_2$},
  title style={font=\small, at={(-0.11,1.03)}, anchor=south west},
  clip=true,
]
  \addplot[holdsK, densely dashed, line width=1.45pt]
    coordinates {(2.4,0.0) (17.8,0.0)};
  \addlegendentry{Certified crease limit $= 0$}

  \addplot[archAmber, line width=1.65pt, mark=diamond*, mark size=2.3pt]
    coordinates { (3,1.2927) (4,0.8494) (5,0.5920) (6,0.3829) (8,0.1732) };
  \addlegendentry{$H_3$ (3D), collar $L^{3/4}$ ($\epsilon_L=L^{-1}$)}

  \addplot[archBlue, densely dashed, line width=1.55pt, mark=square*, mark size=1.9pt, mark options={solid}]
    coordinates { (3,0.9492) (4,0.4718) (5,0.2258) (6,0.0886) (8,0.0121) };
  \addlegendentry{$H_3$ (3D), collar width $2$ ($\epsilon_L=L^{-1}$)}

  \addplot[holdsK, line width=1.75pt, mark=*, mark size=2.0pt]
    coordinates { (3,0.0434) (4,0.0024) (5,0.0076) (6,0.0047) (8,0.0034) };
  \addlegendentry{$H_3$ (3D), local bulk ($\epsilon_L=L^{-2}$)}

  \addplot[archTeal, line width=1.65pt, mark=o, mark size=2.1pt]
    coordinates { (4,0.1140) (7,0.0100) (11,-0.0053) (14,-0.0130) (17,-0.0087) };
  \addlegendentry{$H_2$ (2D rot.), collar $L^{3/4}$ ($\epsilon_L=L^{-1}$)}

  \addplot[black!70, densely dotted, line width=1.35pt, mark=triangle, mark size=2.2pt, mark options={solid}]
    coordinates { (4,-0.0389) (7,-0.0187) (11,-0.0118) (14,-0.0103) (17,-0.0084) };
  \addlegendentry{$H_2$ (2D rot.), local bulk ($\epsilon_L=L^{-2}$)}

  \node[font=\scriptsize, text=archAmber!90!black, align=left, anchor=west, fill=white, fill opacity=0.94,
        text opacity=1, inner sep=1.5pt, rounded corners=1pt] at (axis cs:5.25, 1.06)
    {Small-$L$ above $\varphi(0)$\\[-1pt](Lemma~\ref{lem:upper} asymptotic):\\[-1pt]$H_3$ drops $+1.29 \to +0.17$};
  \draw[->, >=Latex, line width=0.75pt, archAmber!90!black] (axis cs:5.20, 0.96) -- (axis cs:4.15, 0.86);

  \node[font=\scriptsize, text=archTeal!90!black, align=right, anchor=south east, fill=white, fill opacity=0.92,
        text opacity=1, inner sep=1.5pt, rounded corners=1pt] at (axis cs:17.5, 0.14)
    {$H_2$ rotated by $\arctan\sqrt{2}$\\[-1pt]relaxes within $0.009$ of $\varphi(0)$};
  \draw[->, >=Latex, line width=0.75pt, archTeal!90!black] (axis cs:16.5, 0.13) -- (axis cs:16.95, 0.015);

  \node[font=\scriptsize, text=holdsK!90!black, anchor=west, fill=white, fill opacity=0.92,
        text opacity=1, inner sep=1.3pt, rounded corners=1pt] at (axis cs:8.8, -0.155)
    {$H_3$ ($\epsilon_L=L^{-2}$) hugs $\varphi(0)$ within $+0.003$ at $L=8$};
  \draw[->, >=Latex, line width=0.75pt, holdsK!90!black] (axis cs:8.75, -0.135) -- (axis cs:8.08, -0.012);
\end{axis}
\end{tikzpicture}
\caption{\textbf{Structural negative control and multiband non-differentiable creases (certified benchmarks, \S\S 8 and 10).}
(a)~Two-band decoupled shifts $D(z) = \mathrm{diag}(z_1, z_1^{-1})$ at $E = 0.4 + 0.3i$ ($\varphi(E) = 0$). Diagonal-only boundary noise fails completely, remaining pinned at the clean nilpotent value $2\log(1/2) \approx -1.386$, whereas local orbital mixing on the collar or bulk lifts the potential immediately toward $\varphi(E) = 0$.
(b)~Signed finite-size offset $\Phi_L(0) - \varphi(0)$, where $\Phi_L(0) := N^{-1}\log|\det X_L|$, at the non-differentiable Ronkin crease $u = 0$ ($R_0(u) = |u_1| + R_{C_d}(u)$) for the 3D three-band octahedron $H_3$ ($\varphi(0) \approx -0.01057$) and the 2D two-band square $H_2$ rotated by $\arctan\sqrt{2}$ ($\varphi(0) \approx +0.01513$). Finite-size potentials can lie above $\varphi(0)$ at small $L$ because Lemma~\ref{lem:upper} is asymptotic, and relax rapidly toward zero as $L$ grows or $\epsilon_L$ decreases.}
\label{fig:multiband-controls}
\end{figure}

\begin{table}[ht]
\centering
\caption{Three-seed mean normalized log-determinants $\log|\det(X_L - E I)|/N$ across geometries, collar widths, and amplitudes (reference Ronkin minima: $F$ at $0.5 + 0.25i$: $0.351911$; $D$ at $0.4 + 0.3i$: $0$; $H_2$ at $0$: $0.015125$; $H_3$ at $0$: $-0.010567$).}\label{tab:sweep}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Symbol, cut, $L$ & Clean & Width $2$ & $1+\sqrt{L}$ & $1+L^{3/4}$ & Bulk $L^{-1}$ & Bulk $L^{-2}$ \\
\midrule
$F$, diamond, $5$ & $0.126733$ & $0.153194$ & $0.163140$ & $0.158224$ & $0.159531$ & $0.124502$ \\
$F$, diamond, $14$ & $0.185044$ & $0.236630$ & $0.240389$ & $0.240906$ & $0.241503$ & $0.193023$ \\
$F$, diamond, $23$ & $0.199975$ & $0.270393$ & $0.272593$ & $0.272999$ & $0.272822$ & $0.230348$ \\
$F$, square, $23$ & $0.337159$ & $0.337172$ & $0.337255$ & $0.337374$ & $0.337315$ & $0.337166$ \\
$F$, disk, $23$ & $0.311911$ & $0.312254$ & $0.312364$ & $0.312394$ & $0.312101$ & $0.311916$ \\
$D$, square, $17$ & $-1.386294$ & $-0.144014$ & $-0.144626$ & $-0.145330$ & $-0.145435$ & $-0.306316$ \\
$H_2$, rot.\ sq., $17$ & $0.006825$ & $0.007076$ & $0.006403$ & $0.006386$ & $0.006748$ & $0.006773$ \\
$H_3$, octahedron, $8$ & $-0.006939$ & $0.001578$ & $0.102402$ & $0.162641$ & $0.181190$ & $-0.007200$ \\
\bottomrule
\end{tabular}
\end{table}

On the diamond cut of $F$, local collar mixing lifts the log-determinant substantially toward $\varphi(0.5 + 0.25i) \approx 0.351911$ (still showing finite-size separation at $L = 23$; Figure~\ref{fig:before-after}(c)). On $D$ at $L = 17$, replacing local inter-orbital boundary mixing by width-$2$ diagonal-only noise gave $-1.387106$, staying near the clean value $2\log(1/2) \approx -1.386294$ and illustrating the multiband negative control of Section~\ref{sec:eig} (Figure~\ref{fig:multiband-controls}(a)), while $H_2$ and $H_3$ relax rapidly toward their non-differentiable crease limits at $E = 0$ (Figure~\ref{fig:multiband-controls}(b)). Across $555$ GPU records ($1{,}380$ evaluations up to matrix dimension $2{,}499$), rebuilding $204$ primary determinants independently on CPU reproduced every value within $3.2 \times 10^{-14}$ (and $43$ smaller matrices within $1.2 \times 10^{-15}$).

By contrast, direct eigensolvers are acutely ill-conditioned on defective clean cuts: on the clean diamond of $F$ at $L = 9$, mean eigenvalue moduli from complex Schur decomposition and a second eigensolver differed by $4.92 \times 10^{-4}$ (to within $10^{-6}$). Exact integer arithmetic reveals the mechanism: the characteristic polynomial has a zero of multiplicity $19$ with kernel dimensions of successive powers $10, 11, \dots, 19$, forcing a zero Jordan block of size $10$ (at $L = 5$, successive kernel dimensions are $6, 12, 13, 14, 15, 16$). Clean square cuts of $F$ can also be singular at $E = 0$ (rank deficit $1$ at $L = 23$). Direct eigensolver statistics and $42$ nonfinite secondary clean $F$ evaluations at $E = 0$ are therefore excluded from Table~\ref{tab:sweep}.

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:main} and Corollaries~\ref{cor:fixedE}--\ref{cor:gauss} establish that vanishing local finite-range disorder---even confined to a vanishing boundary collar---universally erases the geometry dependence of the limiting bulk empirical eigenvalue measure across all dimensions, band counts, finite-range symbols, and domains with positive Lipschitz radial profiles, without requiring differentiability or attainment of the Ronkin minimum (while eigenvector skin localization remains a separate phenomenon). At the same time, the proof architecture isolates four concrete open questions at the boundary of current theory.

\medskip
\noindent\textbf{Open Question 11.1 (Clean unperturbed disk and generic smooth domains).}
For scalar finite Laurent symbols in two dimensions---specifically the three-hop symbol $f(z_1, z_2) = z_1 + z_2 + t(z_1 z_2)^{-1}$ on the unperturbed Euclidean disk (Open Quantum Problems M17 \cite{OQPM17})---does the almost-everywhere logarithmic potential convergence $N^{-1}\log|\det(T_L - E I)| \to \varphi(E)$ hold with zero disorder? \emph{Why it matters:} Resolving whether boundary curvature rules out the algebraic block-splitting mechanism responsible for clean diamond collapse would clarify when deterministic geometry alone suffices for the amoeba spectral law.

\medskip
\noindent\textbf{Open Question 11.2 (Fixed-width boundary layers in dimensions $d \ge 2$).}
In dimensions $d \ge 2$, under what geometric and symbol conditions does independent local random mixing supported on a fixed $O(1)$ number of boundary layers---and, for genuinely coupled scalar symbols, a single layer of on-site disorder as in \cite[Fig.~4]{WSW24}---suffice for almost-sure convergence of the empirical spectral measure to $(2\pi b)^{-1}\Delta_E\varphi$? \emph{Why it matters:} Closing the gap between the sublinear collar width $w = L^{1 - a/2}$ ($L^{7/8}$ in $d = 2$) proved in Theorem~\ref{thm:main} and fixed-width $O(1)$ layers proved for $d = 1$ in Corollary~\ref{cor:1d} would directly capture minimal surface roughness in physical higher-dimensional crystals.

\medskip
\noindent\textbf{Open Question 11.3 (Minimal local mixing support and symmetry-protected classes).}
For multiband operators ($b \ge 2$), what is the sharpest algebraic condition on the support of the local perturbation between diagonal-only on-site noise (which fails on $\diag(z_1, z_1^{-1})$) and full radius-$K_*$ local mixing---and how does the universal boundary-disorder limit modify under symmetry-preserving disorder such as symplectic class $\mathrm{AII}^\dagger$ Kramers constraints? \emph{Why it matters:} Characterizing minimal symmetry-respecting disorder ensembles governs realization of universal non-Bloch spectra in photonic, acoustic, and topoelectric metamaterials.

\medskip
\noindent\textbf{Open Question 11.4 (Quantitative convergence rates and outlier eigenvalue control).}
Under vanishing local boundary or bulk disorder, what are the sharp finite-size convergence rates for $|N^{-1}\log|\det(X_L - E I)| - \varphi(E)|$ at energies with $\varphi(E) > -\infty$ and for weak distances between the empirical eigenvalue measure and $(2\pi b)^{-1}\Delta_E\varphi$, and how tightly can the outlier count be sharpened below the automatic $o(N)$ bound (or when are all outliers excluded) on compact sets disjoint from the support of $(2\pi b)^{-1}\Delta_E\varphi$? \emph{Why it matters:} While weak convergence already excludes macroscopic mass on such compact sets by the Portmanteau theorem, quantitative rates and sublinear/zero-outlier guarantees determine the system sizes required to observe universal amoeba spectra and isolate boundary-localized outliers in finite experiments and simulations.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

{\raggedright\raggedbottom

}
\end{document}